\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,45,68}
\definecolor{sea}{RGB}{3,93,91}
\definecolor{rust}{RGB}{151,66,30}
\hypersetup{pdftitle={Exact catalytic rigidity of GHZ networks},pdfauthor={},pdfsubject={Local transformations of multipartite pure states},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\boxp}{\boxtimes}
\newcommand{\degen}{\rightsquigarrow}
\newcommand{\res}{\longrightarrow}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\bgr}{\operatorname{gr}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\liso}{\simeq}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Exact catalytic rigidity\\[3pt] of GHZ networks\par}
\end{center}

\begin{abstract}
A GHZ network assigns a diagonal tensor of dimension $D_e$ to each set $e$ of at least two labelled parties. We prove that a local conversion preserving the product of the one-party ranks forces equality of all $D_e$. This holds even for limits of normalized stochastic separable operations returning a fixed finite mixed catalyst. Success probabilities may tend to zero. For each fixed uniformity, distinct labelled CAT ensembles with equally many shares are incomparable, proving the odd-uniform assertion of Ghosh, Pal, Prakash and Shekhawat.

Two results apply beyond networks. For pure inputs and targets, a returned mixed catalyst of rank $r$ gives a pure catalyst after increasing each local auxiliary dimension by a factor of at most $r^2$. This holds for both exact and limiting conversion. For tensors whose local stabilizer projections span the full matrix algebras, a catalytic degeneration gives a catalytic isomorphism with a possibly different auxiliary tensor. The latter assertion holds over algebraically closed fields in every characteristic.

We also prove cancellation of a common network from local isomorphisms of arbitrary tensors, determine the determinant obstruction over finite fields, and construct four-group designs with identical cut data and ranks whose equivalences retain the entire underlying graph.
\end{abstract}

\noindent{\small\color{sea}\textbf{Keywords.} Multipartite entanglement, stochastic local operations, tensor degeneration, hypergraph tensors, optimal filtrations, cancellation.}

\clearpage
\tableofcontents

\medskip
\noindent{\color{sea}\textbf{Reading guide.}}
For the odd-uniform conjecture in its original exact form it suffices to read Sections~\ref{sec:format}--\ref{sec:cuts}. Section~\ref{sec:cycle} adds mixed catalysts. The limit argument combines Section~\ref{sec:limit} with Sections~\ref{sec:flags}--\ref{sec:closed}. The final three sections give cancellation criteria and examples from designs.

\medskip
\noindent{\color{sea}\textbf{Scope.}}
The exact mixed-state argument in Proposition~\ref{prop:paths} works even with changing intermediate auxiliaries of bounded dimensions. The limiting argument requires a fixed input auxiliary state. Section~\ref{sec:limit} gives examples showing why bounded dimensions alone do not suffice there.

\clearpage
\section{The conversion question}\label{sec:intro}

Place a copy of
\[
   \Delta_e(q)=\sum_{a=1}^{q}\bigotimes_{i\in e}u^{(i)}_a
\]
on each of a collection of subsets of a finite set of parties. Each party controls every register incident to it and can act jointly on these registers. For $q=2$ each normalized share is a CAT or Greenberger--Horne--Zeilinger (GHZ) state. What remains of the incidence pattern under local conversion? For example, consider the following two lists of triples on six parties.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
 135&146&236&245\\
 136&145&235&246 .
\end{array}
\]
Every bipartition gives the same Schmidt spectrum in the two rows. The parties' names are fixed. Can the first row be converted into the second, perhaps using a borrowed entangled state that must be returned?

Ghosh, Pal, Prakash and Shekhawat proved incomparability for distinct even-uniform CAT ensembles of equal size and conjectured the corresponding assertion for every odd uniformity at least three \cite[p.~2 and Theorem~2]{GPPS}. Their analysis already identifies the failure of bipartition entropies on triples. The difference between the two rows above is visible in a different test. Contract parties $2,4,6$ jointly. In the top row every nonzero resulting tensor has rank at least two across $1\mid 35$. In the bottom row a rank-one tensor occurs. This test also works in the presence of arbitrary additional pure entanglement because the least rank acquires exactly the same multiplier on both sides.

\subsection{Main results}

Let $I$ be a nonempty finite set. Give each $e\subseteq I$ of size at least two a positive integer $D_e$. Write $X(D)$ for the product of the $\Delta_e(D_e)$, grouping registers by party. An absent edge has $D_e=1$. A party's local dimension is
\[
       d_i(D)=\prod_{e\ni i}D_e.
\]
Use $\boxp$ for grouped product. A restriction $P\res Q$ is an exact transformation by a product of linear maps. A degeneration $P\degen Q$ allows the Zariski closure of these images. All auxiliary spaces are finite dimensional. In a catalytic transformation the same auxiliary tensor occupies the same sites on both sides.

\begin{theorem}[Rigidity]\label{th:main}
Suppose
\begin{equation}\label{eq:budget}
      \prod_{i\in I}d_i(D)=\prod_{i\in I}d_i(E).
\end{equation}
Each of the following conditions forces $D=E$.
\begin{enumerate}
\item Over any field, $X(D)\boxp C\res X(E)\boxp C$ for some nonzero $C$.
\item Over an algebraically closed field of any characteristic, $X(D)\boxp C\degen X(E)\boxp C$ for some nonzero $C$.
\item Over $\C$, with all states normalized, some fixed density operator $\rho$ serves as catalyst for stochastic separable conversion. The normalized outputs may merely converge to the desired system and catalyst on their respective marginals.
\end{enumerate}
Conversely, equality permits the identity transformation.
\end{theorem}

For an $r$-uniform hypergraph with $m$ edges carrying dimension $q$, the product in \eqref{eq:budget} is $q^{rm}$. The theorem thus implies the conjectured incomparability and extends it to a larger class of transformations. For a simple labelled system on $n$ parties the largest incomparable family has size
\[
       \binom{M}{\lfloor M/2\rfloor},\qquad M=\binom nr .
\]
The same answer holds with or without a finite catalyst as specified in the theorem. With different edge sizes, the relevant equality is $\prod_e D_e^{|e|}=\prod_e E_e^{|e|}$.

The reduction from mixed to pure catalysis has no rank-balance or network hypothesis. Success here means a separable completely positive operation with positive probability. A limiting conversion is a sequence of such operations on the same input with normalized outputs approaching the prescribed state.

\begin{theorem}[A finite cycle]\label{th:cycle}
Let $X,Y$ be unit pure states. Suppose a mixed state $\rho$ of rank $r$ on auxiliary spaces $U_i$ enables successful conversion of $X$ to $Y$ with exact return. There is a nonzero pure tensor $C$ on spaces of dimensions at most $r^2\dim U_i$ such that
\[
        X\boxp C\res Y\boxp C .
\]
If the given conversion is only limiting with fixed $\rho$, the conclusion holds with $\degen$ in place of $\res$. Conversely either pure tensor relation gives the corresponding physical conversion with a pure catalyst.
\end{theorem}

The theorem concerns existence of a catalyst. It need not preserve the original catalyst or any positive lower bound on success probability. The cycle comes from a trace of a power of a linear map on the $r^2$-dimensional operator space of the catalyst support. This avoids an assumption that some single Kraus outcome already has a nonzero eigenvalue there.

\begin{theorem}[Replacement under degeneration]\label{th:replacement}
Over an algebraically closed field, let $X,Y$ be nonzero tensors on the same spaces $V_i$. For each of $X$ and $Y$ suppose the projection of its local stabilizer at every $i$ spans $\End(V_i)$. If
\[
           X\boxp C\degen Y\boxp C,\qquad C\ne 0,
\]
then some nonzero $C_0$ on the same auxiliary spaces satisfies
\[
           X\boxp C_0\liso Y\boxp C_0 .
\]
Here $\liso$ denotes isomorphism by invertible local maps.
\end{theorem}

Consequently existence of a catalyst for degeneration is symmetric on this class. The hypothesis is automatic for products of diagonals. An arbitrary catalyst can be unstable, so its special linear orbit closure may have zero as its only closed orbit. We first take a canonical graded tensor of the catalyst and work with a determinant character chosen from its weights. The closed orbit for this new group survives tensoring by either principal tensor.

\subsection{Relation to earlier work}

The distinction between exact and asymptotic multipartite entanglement is basic to the framework of Bennett and collaborators \cite{Bennett}. Bipartite pure-state conversion by deterministic local operations and classical communication (LOCC) is governed by majorization \cite{Nielsen}. Stochastic local conversion admits a tensor description \cite{DVC,ChenRank}. The grouped product of GHZ shares is the hypergraph model of Vrana and Christandl \cite{VranaGHZ}. Related questions include tensor surgery \cite{Surgery}, asymptotic conversions between GHZ and $W$ states \cite{VranaW}, and network inference from local measurements \cite{Topology}. Here the data are the tensors themselves and we impose no many-copy rate limit. The term hypergraph refers throughout to separate shares on the edges. The controlled-phase construction of hypergraph states \cite{Guhne} uses a single qubit at each vertex and defines a different model.

Jonathan and Plenio introduced entanglement-assisted local manipulation with return \cite{JP}. Mixed states, multiple copies, self-catalysis and finite catalyst sizes lead to distinct questions \cite{EW,Duan,Duarte,FiniteCat,Datta}. For stochastic pure-state catalysis Chen, Chitambar, Duan, Ji and Winter use a direct sum of intermediate tensors for a multiple-copy conversion \cite[Lemma~9 and Theorem~10]{ChenRank}. Our direct sum uses a cycle extracted from stationary mixed-state return. It also applies to a limit of postselected transformations, where the individual filters can be unbounded after normalization.

For comparison, the exact catalysts in \cite{HexUniversal} are auxiliary tensors for restrictions of tensor pencils, where minimum ranks in slice spaces control the possible sizes. In an especially close antecedent, Pineda Montoya proves multiplicativity of the full centroid dimension in the common-image description and gives a saturation test for a diagonal with a returned catalyst \cite[Lemma~13.4 and Theorem~13.6]{Pineda}. We use the common images for every subset of parties and evaluate them on networks with overlapping shares. This recovers all edge parameters, including those of lower arity. Here the role of symmetry is to force flags on the enlarged spaces to come from the auxiliary spaces. No extra restriction is imposed on the local linear maps.

We study cancellation under two sets of hypotheses. Theorem~\ref{th:main} specifies both principal tensors and allows an arbitrary catalyst. In Section~\ref{sec:cancel} we specify a common GHZ network and allow arbitrary principal tensors for exact isomorphism. The latter proof uses direct-sum uniqueness for multilinear forms and for tuples of matrices. Section~\ref{sec:det} determines when the same cancellation works with determinant one at every party. Section~\ref{sec:design} illustrates the loss of information in rank data even when site permutations are allowed.

\section{Local maps and supports}\label{sec:format}

Throughout the algebraic arguments $K$ is a field. We always have finitely many parties, positive finite local dimensions and a specified ordering when taking coordinate matrices. Put
\[
     V_A=\bigotimes_{i\in A}V_i,\qquad V_\varnothing=K
\]
for $A\subseteq I$. Rearrangements of tensor factors between displays are the canonical ones. Thus $T\boxp C$ belongs to $\bigotimes_i(V_i\otimes U_i)$ if $T\in V_I$ and $C\in U_I$. For $T\ne0$ write
\begin{align}
       L_A(T)&=\im\big(V_{I\setminus A}^*\res V_A\big),
                \label{eq:support}\\
       r_A(T)&=\dim L_A(T).
\end{align}
The arrow in \eqref{eq:support} is contraction against $T$. The number $r_A$ is the flattening rank across the cut with side $A$. A subscript $i$ denotes the singleton $\{i\}$. The subspace $L_i(T)$ is the smallest space at party $i$ in which $T$ can be written. A tensor is \emph{concise} if $L_i(T)=V_i$ for every $i$. Choosing a complement at each site shows $T\in\bigotimes_i L_i(T)$.

\begin{lemma}[Rank balance]\label{lem:balance}
For all nonzero $T,C$,
\[
   L_A(T\boxp C)= L_A(T)\otimes L_A(C),\qquad
   r_A(T\boxp C)=r_A(T)r_A(C)
\]
after regrouping. If $T\boxp C\degen T'\boxp C$ then $r_A(T)\ge r_A(T')$ for every $A$. Equality of the products of all one-site ranks forces equality at each site. For an exact restriction in this equality case, the induced maps on local supports are invertible.
\end{lemma}

\begin{proof}
Product covectors span the space of joint contractions on the complementary side and their images are the corresponding products. A product of local maps multiplies each flattening on the left and right by linear maps. The upper bound on the resulting rank persists in the closure because it is given by vanishing minors. The factor $r_A(C)$ is positive. Thus all one-site ranks can only decrease, giving the assertion about equality. For an exact restriction the output support is contained in the image of the corresponding input support. Equality of their dimensions forces that image to be the full output support with zero kernel on the input support.
\end{proof}

\subsection{The edge parameters}

For $|e|\ge2$ the $i$th register of $\Delta_e(d)$ is $K^d$ if $i\in e$ and $K$ otherwise. We use the basis $u_1,\ldots,u_d$ on a nontrivial register, with entry one on the other registers. Define
\[
    X(D)=\mathop{\boxp}_{e\subseteq I,\ |e|\ge2}\Delta_e(D_e).
\]
Parallel shares on an edge combine multiplicatively. Indeed the simultaneous label $(a,b)$ on all incident sites may be identified with an element of $[uv]$ for two label sets of sizes $u$ and $v$. We use $[m]=\{1,\ldots,m\}$. For determinant questions we retain the same order of local factors on the two sides of each comparison.

An edge crosses $A$ if it meets both $A$ and $I\setminus A$. The two sets of words determined by the edge labels on the two sides of a crossing form linearly independent families. Hence
\begin{equation}\label{eq:cut}
        r_A(X(D))=\prod_{e\text{ crossing }A}D_e .
\end{equation}
In particular all the network tensors are concise and $r_i(X(D))=d_i(D)$. Over $\C$, with orthonormal bases and normalized states, the Schmidt coefficients at each cut are equal on their support. The entropy at that cut is $\log r_A$ in the chosen logarithm base.

\subsection{Closures and the operational model}

The set of images of a fixed tensor under product linear maps to prescribed spaces is the image of a polynomial map from a product of matrix spaces. In equal formats its closure agrees with the closure of the orbit under the product of the general linear groups. Indeed invertibles are dense in the domain over an algebraically closed field. Over $\C$ the Euclidean and Zariski closures of the image coincide. Here one uses constructibility of the image and Euclidean density of every nonempty Zariski open subset in an irreducible complex variety \cite{MumfordRed,Shafa}. Equivalently, on each irreducible component of a constructible set's closure the set contains a dense open subset away from the other components. One can approach boundary points along complex algebraic curves meeting this open subset.

For the physical interpretation use complex Hilbert spaces. Every nonzero product map can be rescaled at each site to a contraction, which is a possible local success outcome. Coordinating the successes by classical communication realizes a nonzero output with positive probability. An exact tensor restriction to a unit vector therefore gives a stochastic LOCC transformation. A sequence of restrictions with nonzero limit gives the corresponding limit of normalized outputs. No control of the norms of the individual maps is implicit in a degeneration.

A successful separable operation has the form
\begin{equation}\label{eq:kraus}
    \Phi(A)=\sum_{j=1}^s K_j A K_j^*,\qquad
    K_j=\bigotimes_{i\in I}K_{ji},\qquad
    \sum_j K_j^*K_j\le 1 .
\end{equation}
Each $K_{ji}$ can act jointly on the system and the catalyst at party $i$. This class contains success events of LOCC protocols \cite{LOCC}. The difference between deterministic separable and LOCC transformations can matter \cite{CD,CCL}. We only need this inclusion for the impossibility statements. For an exact pure output, positivity forces each branch to have range on the input support contained in the target line. At least one branch is nonzero there. Mixed return requires a separate argument since the joint output need no longer have rank one.

\section{Two local tests for the edges}\label{sec:tests}

One test looks for vectors that can be produced by acting at any one of several sites. A second looks for low-rank vectors after discarding information outside a chosen set of sites. They recover the edge parameters in opposite orders.

\subsection{Common one-party variations}

For $A\in\End(V_i)$ let $A_i$ mean its action at site $i$ and identity elsewhere. Put
\begin{equation}\label{eq:h}
    M_i(T)=\{A_i T:A\in\End(V_i)\},\qquad
    h_S(T)=\dim\bigcap_{i\in S}M_i(T),\qquad |S|\ge2 .
\end{equation}
When $S=I$ and $|I|\ge3$, this is precisely the common-image dimension $z(T)$ of \cite[Lemma~13.4]{Pineda}. For the underlying centroid and its local versions see Brooksbank, Maglione and Wilson \cite{BMW}. We include the multiplicativity argument for general $S$ and arbitrary fields.

These intersections contain $T$. A local isomorphism carries $M_i(T)$ onto the corresponding space of the image by conjugating $A$. The intersection dimensions are also unchanged on replacing the ambient spaces by $L_i(T)$. In fact at each party $j$ there is an $i\in S$ different from $j$. Membership in $M_i(T)$ ensures support in $L_j(T)$ at that party. Thus the intersection already lies in the product of all supports. Projecting the operators onto those supports and extending operators from the supports gives both inclusions.

\begin{theorem}[Upper containment products]\label{th:h}
For any two nonzero tensors on $I$ one has
\[
       h_S(T\boxp C)=h_S(T)h_S(C).
\]
For every GHZ network,
\begin{equation}\label{eq:networkh}
h_S(X(D))=
\begin{cases}
 \displaystyle\prod_{e\supseteq S}D_e,& |S|\ge3,\\[4pt]
 \displaystyle D_S^2\prod_{e\supsetneq S}D_e,& |S|=2.
\end{cases}
\end{equation}
These invariants determine $D$ over every field.
\end{theorem}

\begin{proof}
Endomorphisms of $V_i\otimes U_i$ are spanned by products. Unpacking the grouping gives
\[
       M_i(T\boxp C)=M_i(T)\otimes M_i(C).
\]
In $V\otimes W$, for subspaces $A\subseteq V$ and $B\subseteq W$, one has
\[
    A\otimes B=(A\otimes W)\cap(V\otimes B)
\]
by choosing adapted bases. Intersecting these expressions for several $A_i,B_i$ gives $(\bigcap_i A_i)\otimes(\bigcap_i B_i)$, since intersection in a single factor commutes with tensoring by a vector space. Taking dimensions proves multiplicativity.

For a single edge, if $S$ contains a site outside that edge the intersection is the line through the tensor. On a two-party edge each endpoint generates the full space of matrices by acting on the identity matrix. This gives the square in \eqref{eq:networkh}. For $|e|\ge3$ and $i\in e$, the words spanning $M_i$ are exactly those with one common label on $e\setminus\{i\}$ and arbitrary label at $i$. Two distinct such conditions force the entire word to be constant, since at least one further site belongs to both common-label sets. All diagonal words occur. The spaces are coordinate subspaces, so this counts the intersection dimension.

Multiplying the single-edge answers gives \eqref{eq:networkh}. Descending by size, divide by the factors for strict supersets already recovered. At a pair take the positive integer square root. These operations are on positive integers even when $K$ has positive characteristic.
\end{proof}

\begin{corollary}\label{cor:common}
For any nonzero $C$,
\[
     X(D)\boxp C\liso X(E)\boxp C
        \quad\Longleftrightarrow\quad D=E .
\]
The same conclusion holds for isomorphism of local supports.
\end{corollary}

\begin{proof}
Cancel the positive integers $h_S(C)$ and apply Theorem~\ref{th:h}. Equality of all parameters identifies the tensors in the given bases.
\end{proof}

Together with Lemma~\ref{lem:balance} this proves part~1 of Theorem~\ref{th:main}. It also gives the exact pure-state assertion of \cite[p.~2]{GPPS} by the branch argument following \eqref{eq:kraus}.

\subsection{Ranks in a joint contraction space}

For $v\in S$ and $|S|\ge2$ define
\[
 m_{S,v}(T)=
 \min_{0\ne Z\in L_S(T)} r_{\{v\}}(Z),
\]
where $Z$ is viewed as a tensor on $S$. The complement of $S$ may contract jointly. The minimum is attained because possible nonzero ranks form a finite set of positive integers. Local isomorphisms at $S$ preserve these ranks, and invertible changes outside $S$ preserve the family of contractions.

\begin{theorem}[Lower containment products]\label{th:m}
For every nonzero $C$ over every field,
\begin{equation}\label{eq:min}
 m_{S,v}(X(D)\boxp C)=
 m_{S,v}(C)\!\!\prod_{v\in e\subseteq S}D_e .
\end{equation}
Consequently these data with a fixed common auxiliary tensor also distinguish every pair of networks.
\end{theorem}

\begin{proof}
Separate the edges into internal, crossing and external relative to $S$. The internal factors give the line through their product $T_{\rm int}$ in $L_S$. Each crossing edge gives the span of the constant words on $e\cap S$, one for each possible label. An external edge contributes just scalars. Thus every element of the contraction space is uniquely of the form
\[
     T_{\rm int}\otimes\sum_\alpha w_\alpha\otimes Z_\alpha ,
        \qquad Z_\alpha\in L_S(C),
\]
where $w_\alpha$ runs over the crossing words in their own registers. These are distinct coordinate vectors, each a product across the parties in $S$.

The rank of $T_{\rm int}$ across $v\mid S\setminus\{v\}$ is the product in \eqref{eq:min}. For a nonzero sum choose one nonzero coefficient $Z_\alpha$. Projecting the crossing registers onto its word is a product of coordinate covectors and cannot increase that cut rank. Thus the remaining rank is at least $m_{S,v}(C)$. Conversely the tensor with just one word and a minimizing coefficient attains that value. Multiplicativity across the fixed internal factor proves the formula.

Recover $D_S$ in increasing order of $|S|$ by choosing any $v\in S$ and dividing out the proper subedges containing $v$ after cancellation of $m_{S,v}(C)$.
\end{proof}

The minimum in \eqref{eq:min} involves a potentially difficult subspace problem for general tensors. The dimensions in \eqref{eq:h} require only intersections of explicitly given linear spaces. The second test has a useful physical interpretation. In a simple triple system, a triple is present precisely when no joint contraction on its complement can give a nonzero tensor of rank one across a specified one-versus-two split of that triple, provided all present dimensions exceed one and there is no catalyst.

\subsection{Degeneration for uniform systems}

A semicontinuity observation gives a direct proof of the uniform case under pure catalytic degeneration. This proof avoids all reductive group theory.

\begin{lemma}\label{lem:hupper}
Suppose $P\degen Q$ over an algebraically closed field and all one-site ranks are preserved. Then $h_S(P)\le h_S(Q)$ for $|S|\ge2$.
\end{lemma}

\begin{proof}
One may first pass to the supports on both sides. For the source this just restricts the domain of each local map, and one may extend all such maps back. For the target project onto the supports, using continuity and the fact that the projection fixes the target. The two tensors are now concise on spaces of the same dimensions $a_i$. Choose identifications. The degeneration is a local orbit closure.

For a fixed $i_0\in S$ consider the linear map
\[
   \bigoplus_{i\in S}\End(K^{a_i})\res
   \bigoplus_{i\in S\setminus\{i_0\}} \bigotimes_j K^{a_j},
   \qquad (A_i)_i\longmapsto (A_iT-A_{i_0}T)_{i\ne i_0}.
\]
Here $A_iT$ means action on just the indicated slot. For concise $T$, each evaluation $A_i\mapsto A_iT$ is injective because contractions onto $i$ span the whole space. The kernel therefore has dimension $h_S(T)$. Kernel dimension can only increase at specialization by the minor conditions. Apply this to the orbit and its concise limit.
\end{proof}

\begin{proposition}\label{prop:uniform}
Suppose both networks have only edges of size $r\ge2$ and satisfy \eqref{eq:budget}. Then $X(D)\boxp C\degen X(E)\boxp C$ with any nonzero $C$ forces $D=E$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:balance} the one-site ranks of the products agree. Lemma~\ref{lem:hupper} and multiplicativity give $h_S(X(D))\le h_S(X(E))$. For $|S|=r$, these numbers are $D_S,E_S$ for $r\ge3$ and their squares for $r=2$. Hence every $D_S\le E_S$. Taking products, \eqref{eq:budget} gives equality throughout.
\end{proof}

With multiple arities a strict gain in an upper containment product may hide a loss on a smaller edge. For instance, take a triangle of dimension-two pair shares and compare it with a single dimension-four triple. Both have local ranks four. The three values of $h_S$ on pairs are four for each tensor, and the value for the whole triple increases from one to four. Lemma~\ref{lem:hupper} permits the direction from triangle to triple. Theorem~\ref{th:replacement} will exclude it even with an unstable catalyst.

\section{Cut data and incomparable layers}\label{sec:cuts}

The edge test explains why bipartitions can miss the distinction in the opening example. We record exactly what all cut ranks determine on a uniform layer.

\subsection{Fourier coefficients of the log ranks}

For a sign vector $x\in\{1,-1\}^I$ let $A(x)=\{i:x_i=1\}$,
\[
    f_D(x)=\log r_{A(x)}(X(D)),\qquad x_R=\prod_{i\in R}x_i .
\]
These are real functions, independently of the field of the tensors. Write $\widehat f_D(R)$ for the coefficient of $x_R$ in the orthonormal character basis with uniform measure on the cube. Orthogonality follows by averaging a sign that appears exactly once in a product of two distinct characters.

\begin{proposition}\label{prop:cutfourier}
For nonempty $R$,
\[
 \widehat f_D(R)=
 \begin{cases}
   \displaystyle-\sum_{e\supseteq R}2^{1-|e|}\log D_e,
                         & |R|\ \text{even},\\
   0,                    & |R|\ \text{odd}.
 \end{cases}
\]
The nonempty coefficients determine the constant one.
\end{proposition}

\begin{proof}
The indicator that all signs agree on $e$ is
\[
    2^{-|e|}\!\left(\prod_{i\in e}(1+x_i)+
                           \prod_{i\in e}(1-x_i)\right)
    = 2^{1-|e|}\!\sum_{\substack{R\subseteq e\\ |R|\ {\rm even}}} x_R.
\]
Subtract from one, weight by $\log D_e$ and sum over edges using \eqref{eq:cut}. Finally $f_D(1,\ldots,1)=0$.
\end{proof}

For even $r$ the coefficients of degree $r$ on an $r$-uniform system immediately recover each $D_e$. For odd $r\ge3$, all cut data are equivalent to the collection
\begin{equation}\label{eq:codeg}
         \left(\sum_{e\supseteq R,\ |e|=r}\log D_e\right)_{|R|=r-1}.
\end{equation}
Indeed summing the entries of \eqref{eq:codeg} over $R$ containing a fixed $S$, $|S|\le r-1$, counts each $e\supseteq S$ exactly $r-|S|$ times. This yields all lower coefficients too. For equal nontrivial edge dimensions and simple systems the entries are common multiples of the usual codegrees. This recovers the parity distinction underlying the partial-entropy argument in \cite{GPPS}.

\subsection{A family invisible to every cut}

Take $r$ disjoint pairs of parties $(i,0),(i,1)$ and, for each binary word $b$ of length $r$, let
\[
          e_b=\{(1,b_1),\ldots,(r,b_r)\}.
\]
Use all words of even parity for one system and all words of odd parity for the other, with the same dimension $q\ge2$. Each $(r-1)$-set meeting $r-1$ distinct pairs extends once in each collection. Other $(r-1)$-sets have no completions. For odd $r\ge3$ all cut ranks thus agree. The two systems for $r=3$ give the opening example in Figure~\ref{fig:parity}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \s/\heading in {0/Even,6/Odd}{
\begin{scope}[shift={(\s,0)}]
\node[ink,font=\small\bfseries] at (1.8,2.75){\heading\ parity};
\foreach \x/\a/\b in {0/1/2,1.8/3/4,3.6/5/6}{
 \draw[ink!20,densely dashed] (\x,0)--(\x,2);
 \node[ink,above,font=\small] at (\x,2.02){$\a$};
 \node[ink,below,font=\small] at (\x,-.02){$\b$};}
\ifnum\s=0
 \draw[sea,thick] (0,2)--(1.8,2)--(3.6,2);
 \draw[rust,thick] (0,2)--(1.8,0)--(3.6,0);
 \draw[sea,thick,dashed] (0,0)--(1.8,2)--(3.6,0);
 \draw[rust,thick,dashed] (0,0)--(1.8,0)--(3.6,2);
\else
 \draw[sea,thick] (0,2)--(1.8,2)--(3.6,0);
 \draw[rust,thick] (0,2)--(1.8,0)--(3.6,2);
 \draw[sea,thick,dashed] (0,0)--(1.8,2)--(3.6,2);
 \draw[rust,thick,dashed] (0,0)--(1.8,0)--(3.6,0);
\fi
\foreach \x in {0,1.8,3.6}\foreach \y in {0,2}\fill[ink] (\x,\y) circle (2pt);
\end{scope}}
\end{tikzpicture}
\caption{Each triple is one path, read left to right with a fixed colour and line style. The two families have the same pair codegrees. In the left family $h_{\{1,3,5\}}=q$, while in the right family it is one.}\label{fig:parity}
\end{figure}

Even ordinary tensor rank is the same. A cut separating one entire pair from the remaining pairs meets every edge. Its flattening rank $q^{2^{r-1}}$ equals the number of simple tensors in the full expansion. The same argument works in the closure and for every grouped power. Yet the systems are incomparable by Proposition~\ref{prop:uniform}. Flipping the two parties in one pair interchanges the systems, which shows why fixing the parties matters. Section~\ref{sec:design} gives examples resisting all relabellings.

\subsection{The width}

\begin{theorem}\label{th:width}
Fix $2\le r\le n$ and $q\ge2$. Consider the simple labelled $r$-uniform systems with dimension $q$ on every present edge. Under each of the conversion models of Theorem~\ref{th:main}, and also under exact deterministic LOCC, their width is
\[
          \binom{M}{\lfloor M/2\rfloor},\qquad M=\binom nr .
\]
\end{theorem}

\begin{proof}
Take the entire middle layer in the Boolean lattice of the $M$ possible edges. Any two distinct elements have the same number of edges and satisfy the balance hypothesis. For the exact pure and algebraic limiting models incomparability follows already from Corollary~\ref{cor:common} and Proposition~\ref{prop:uniform}. For mixed catalysts use Theorem~\ref{th:cycle}, proved below, followed by the same arguments. This proves the lower bound.

Conversely edge inclusion allows local deletion. For a product map evaluate every surplus register on its first basis coordinate. For deterministic LOCC discard the surplus registers, since the shares are independent. An incomparable family $\mathcal F$ is therefore a Boolean antichain. In a random ordering of all edges, at most one initial segment belongs to $\mathcal F$. A given $k$-set is such a segment with probability $\binom{M}{k}^{-1}$. Taking expectations gives
\[
     \sum_{F\in\mathcal F}\binom{M}{|F|}^{-1}\le1.
\]
The largest binomial coefficient occurs at the middle, giving the result by the classical argument of Sperner and Lubell \cite{Sperner,Lubell}.
\end{proof}

For the exact deterministic assertion no mixed-state reduction is needed. The result includes the even case in \cite[Theorem~4]{GPPS} and gives the same width in the odd case.

\section{Extracting a pure catalyst}\label{sec:cycle}

We prove Theorem~\ref{th:cycle} first for exact conversion. In this section all spaces are complex. Write $U=\bigotimes_i U_i$ for the joint auxiliary space, let $\rho$ be a density operator on $U$, and set
\[
                W=\im\rho,\qquad r=\dim W.
\]
The subspace $W$ can be entangled and need not itself have specified local factors. We regard each of its vectors as a tensor in $U$.

\subsection{Restriction to the occupied subspace}

Let $X,Y$ be the unit system vectors, with possibly different local dimensions. A positive operator on the joint output with system marginal $\proj{Y}$ has support in $\C Y\otimes U$. In fact its trace against the projection onto $Y^\perp\otimes U$ vanishes. Writing the trace as the squared Hilbert--Schmidt norm of that projection times the positive square root proves the support assertion. Specifying the other marginal to be $\rho$ now fixes the joint state to be $\proj{Y}\otimes\rho$. This argument allows correlations in the initial specification of the return condition.

Suppose \eqref{eq:kraus} succeeds with probability $p>0$. For each outcome define a linear map on $W$ by
\[
             R_j c=p^{-1/2} K_j(X\boxp c).
\]
Under the canonical rearrangement of output registers, the return equation reads
\begin{equation}\label{eq:return}
              \sum_j R_j\rho R_j^*=\proj{Y}\otimes\rho .
\end{equation}
Here and below $\rho$ in a product on $W$ denotes its positive definite restriction to $W$.

\begin{lemma}\label{lem:stationary}
If linear maps $R_j$ on $W$ with joint output codomain satisfy \eqref{eq:return}, there are unique $B_j\in\End(W)$ such that
\[
    R_jc=Y\boxp B_jc,\qquad
    \sum_j B_j\rho B_j^*=\rho .
\]
\end{lemma}

\begin{proof}
Each summand in \eqref{eq:return} is positive semidefinite and is bounded above by the sum. Its range is therefore contained in $\C Y\otimes W$. This range is exactly the image of $R_j$, since $\rho$ is invertible on $W$. Taking the coefficient along $Y$ gives $B_j$. Substitution gives the second identity.
\end{proof}

No invariance of $\rho$ under an individual outcome is needed. The simultaneous return identity makes the following finite-dimensional trace argument available.

\subsection{The length of a cycle}

\begin{lemma}[A word with nonzero trace]\label{lem:trace}
Let $B_1,\ldots,B_s$ be endomorphisms of a complex space of dimension $r$. Suppose $\Psi(A)=\sum_j B_j A B_j^*$ has a nonzero eigenvalue on the space of all complex $r$ by $r$ matrices. There is a word $j_1,\ldots,j_k$ with $1\le k\le r^2$ such that
\[
                     \tr(B_{j_k}\cdots B_{j_1})\ne0 .
\]
\end{lemma}

\begin{proof}
Write $\operatorname{Tr}$ for the trace on endomorphisms of the matrix space. If the first $r^2$ positive power traces of $\Psi$ were all zero, Newton's identities would make every nonleading coefficient of its characteristic polynomial zero. Indeed for elementary symmetric functions $e_m$ of its eigenvalues, including multiplicities, one has $e_0=1$ and
\[
       m e_m=\sum_{\ell=1}^m(-1)^{\ell-1}
                    e_{m-\ell}\operatorname{Tr}(\Psi^\ell).
\]
This contradicts the hypothesis.

For a single matrix $B$ the matrix units show that the trace of the linear map $A\mapsto BAB^*$ is $\sum_{a,b}B_{aa}\overline{B_{bb}}=|\tr B|^2$. Consequently
\begin{equation}\label{eq:tracewords}
  \operatorname{Tr}(\Psi^k)=
  \sum_{j_1,\ldots,j_k}|\tr(B_{j_k}\cdots B_{j_1})|^2 .
\end{equation}
Choose $k$ with nonzero power trace. At least one summand is positive.
\end{proof}

For Lemma~\ref{lem:stationary}, $\rho$ is a fixed vector of $\Psi$ in the matrix space. Choose the word from Lemma~\ref{lem:trace} and a nonzero eigenvector $c_0$ of its product for an eigenvalue $\lambda\ne0$. Such an eigenvalue exists because its trace is nonzero. Set
\[
   c_a=B_{j_a}c_{a-1}\quad(1\le a\le k).
\]
All these vectors belong to $W$ and are nonzero, since $c_k=\lambda c_0$. The indices have been chosen once for the entire cycle.

\begin{example}
On a two-dimensional space consider $B_1=\ket{1}\bra{0}$ and $B_2=\ket{0}\bra{1}$. Their map fixes the maximally mixed state. Each individual matrix squares to zero. Their product in one order fixes $\ket{0}$ and in the other fixes $\ket{1}$. Even a stationary full-rank density operator can require a word of length greater than one in a prescribed Kraus family.
\end{example}

\subsection{Coherent direct sum}

For each $0\le a<k$ we have a product linear map $F_a$ satisfying
\begin{equation}\label{eq:edgecycle}
      F_a(X\boxp c_a)=Y\boxp c_{a+1\bmod k}.
\end{equation}
Use the corresponding $p^{-1/2}K_{j_{a+1}}$ and absorb the scalar $\lambda^{-1}$ into one party of the final map. A global scalar can always be placed at a single party. Write $F_a=\bigotimes_i F_{ia}$.

At party $i$ give the auxiliary system a new label register $\C^k$. In the product of these enlarged spaces put
\begin{equation}\label{eq:catdirect}
  C=\sum_{a=0}^{k-1}\left(\bigotimes_{i\in I}\ket{a}_i\right)\boxp c_a .
\end{equation}
The labels in all occupied terms agree across the parties. As the label sectors are disjoint, $C\ne0$. At each party use the single local map
\[
        \widetilde F_i=
          \sum_{a=0}^{k-1}\ket{a+1\bmod k}_i\bra{a}_i
                                    \otimes F_{ia},
\]
with factors reordered to place the new label first. On the term labelled $a$, the only surviving product of blocks uses exactly $F_a$, as in Figure~\ref{fig:cycle}. Therefore
\[
      \left(\bigotimes_i\widetilde F_i\right)(X\boxp C)=Y\boxp C .
\]
The extra label dimension is $k\le r^2$ at each party. This proves the exact forward assertion of Theorem~\ref{th:cycle}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick]
\foreach \x/\a in {0/0,3.3/1,6.6/2}{
\node[draw=ink,rounded corners,minimum width=2.25cm,minimum height=0.8cm] (a\a) at (\x,0) {$X\boxp c_{\a}$};
\node[draw=sea,rounded corners,minimum width=2.25cm,minimum height=0.8cm] (b\a) at (\x,-2.6) {$Y\boxp c_{\a}$};
\node[above=2pt of a\a,font=\small,text=ink]{label $\a$};}
\draw[->,sea] (a0.south)--node[above right,font=\small]{$F_0$}(b1.north);
\draw[->,sea] (a1.south)--node[above right,font=\small]{$F_1$}(b2.north);
\draw[->,rust] (a2.east)--++(.4,0)--++(0,-3.55)--node[below,font=\small]{$F_2$}(0,-3.55)--(b0.south);
\end{tikzpicture}
\caption{A cycle of length three. The local maps route disjoint input sectors to the next sectors. All three arrows occur in one product map, with the closing scalar incorporated into $F_2$.}\label{fig:cycle}
\end{figure}

There is a second consequence of the word construction. Apply the $k$ maps successively to fresh copies of $X$, always using the previous output auxiliary tensor as the next input. This gives
\[
      X^{\boxp k}\boxp c_0\res Y^{\boxp k}\boxp c_0
\]
without label registers. In general $c_0$ may be entangled, so this identity alone gives no unassisted multiple-copy conversion. Formula~\eqref{eq:catdirect} gives a one-copy assertion.

\subsection{Return with a common support}

The trace proof needs only the presence of a nonzero eigenvalue. For exact transformations there is a useful weakening of return if the output support is still the entire input support.

\begin{proposition}\label{prop:supportreturn}
Suppose a stochastic separable operation sends $\proj{X}\otimes\rho$ upon success to $\proj{Y}\otimes\sigma$, where $\rho$ and $\sigma$ have the same range $W$ of dimension $r$. Then there is a pure catalyst for $X\res Y$ in the sense of Theorem~\ref{th:cycle}, with the same dimension bound.
\end{proposition}

\begin{proof}
The proof of Lemma~\ref{lem:stationary} gives $\Psi(\rho)=\sigma$. Since both operators are positive definite on $W$, some $\delta>0$ satisfies $\sigma\ge\delta\rho$. Positivity gives $\Psi^m(\rho)\ge\delta^m\rho$ for all $m\ge1$. Thus $\Psi$ is not nilpotent. It has a nonzero eigenvalue by the characteristic polynomial identity. Apply Lemma~\ref{lem:trace} and \eqref{eq:catdirect}.
\end{proof}

For balanced GHZ networks even a change of the spectrum of the borrowed state, with its occupied subspace held fixed, therefore cannot help. The support equality is essential in this argument. Consumption of a pure entangled share, leaving a product vector, changes the support even though both density operators have rank one.

\subsection{A direct proof for balanced networks}

The mixed-state conclusion for exact return admits an independent proof using ranks along branches. It also applies to a more general sequence of auxiliaries with potentially different spaces at each step, provided all their local dimensions remain bounded.

\begin{proposition}\label{prop:paths}
Suppose $X=X(D)$ and $Y=X(E)$ satisfy \eqref{eq:budget}. Fix integers $u_i\ge1$. Assume that for arbitrarily large $N$ there are nonzero auxiliary tensors $c_0,\ldots,c_N$, each of local dimensions at most $u_i$ at site $i$, and product restrictions
\[
           X\boxp c_j\res Y\boxp c_{j+1}
                    \qquad(0\le j<N).
\]
Then $D=E$.
\end{proposition}

\begin{proof}
Write $d_i=d_i(D)$ and $d_i'=d_i(E)$. Monotonicity of one-site ranks along the path gives
\[
       (d_i')^N r_i(c_N)\le d_i^N r_i(c_0).
\]
The endpoint auxiliary ranks lie between one and $u_i$. Taking $N$th roots and using unbounded path lengths gives $d_i'\le d_i$ for every $i$. Equality of products forces equality termwise. Along any path every $r_i(c_j)$ is now nonincreasing.

Across all parties there are at most $\sum_i(u_i-1)$ steps at which any rank drops. Removing these steps leaves a bounded number of intervals, one of which must have arbitrarily large length $L$ as $N$ grows. On that interval the restrictions are isomorphisms of local supports by the last argument of Lemma~\ref{lem:balance}. If its endpoints are $a,a+L$, multiplicativity in Theorem~\ref{th:h} gives
\[
             h_S(X)^L h_S(c_a)=h_S(Y)^L h_S(c_{a+L})
\]
for every $|S|\ge2$. The endpoint factors are positive integers at most $\prod_i u_i$. Taking $L$th roots forces $h_S(X)=h_S(Y)$, and \eqref{eq:networkh} gives $D=E$.
\end{proof}

For exact mixed return Lemma~\ref{lem:stationary} yields $\Psi^N(\rho)=\rho$ for all $N$. At least one product of $N$ matrices $B_j$ is nonzero. Start with a vector on which this product is nonzero, and follow its successive factors. This produces the required path. The probability of following any chosen path can be arbitrarily small. The argument uses only the existence of its nonzero successive vectors.

\section{Limits of successful operations}\label{sec:limit}

We now allow the success probability to tend to zero. The normalized local maps may become unbounded on the full input spaces. Only their action on the fixed input system tensored with $W$ will be used.

\subsection{Uniformly many product branches}

\begin{lemma}\label{lem:branches}
For fixed joint input and output dimensions $a,b$, every separable success map can be represented by at most $(ab)^2$ product Kraus operators. This remains true for limits of separable success maps.
\end{lemma}

\begin{proof}
Use the Choi matrix of the map \cite{Choi}. In matrix-unit coordinates it is the sum of the rank-one projectors onto the vectorizations of the Kraus operators, using unnormalized vectors. After regrouping input and output coordinates by site, product Kraus operators vectorize to product vectors. Conversely each such vector can be reshaped into a product operator. The Choi matrix determines the map, as its blocks are the images of the input matrix units.

Normalize the nonzero Choi matrix to have trace one. It lies in the convex hull of the rank-one projections onto unit product vectors. This generating set is compact. Its affine ambient dimension is at most $(ab)^2-1$ in the real vector space of Hermitian matrices. In any longer convex combination, affine dependence gives a nonzero real perturbation of the weights preserving the matrix and the sum of weights. Move to an endpoint where one weight vanishes and the others remain nonnegative. Iterating proves the bound, which is the finite-dimensional Carath\'eodory argument \cite[Theorem~17.1]{Rockafellar}. It also proves compactness of the hull as the image of a compact product with a simplex. The cone is closed by taking traces and separating the zero limit. Rescale to the original trace and reshape the weighted vectors. A zero map requires no nonzero branches.
\end{proof}

\subsection{Taking the limit on the occupied space}

\begin{proposition}\label{prop:limit}
Let the system and auxiliary marginals of normalized successful outputs from a fixed input $\proj{X}\otimes\rho$ converge in trace norm to $\proj{Y}$ and $\sigma$, respectively. Suppose $\im\sigma=\im\rho=W$. Then some nonzero pure auxiliary tensor $C$ of the dimensions in Theorem~\ref{th:cycle} satisfies
\[
               X\boxp C\degen Y\boxp C.
\]
\end{proposition}

\begin{proof}
Compactness of the density matrices gives a joint limit along a subsequence. The pure limiting system marginal forces this limit to be $\proj{Y}\otimes\sigma$ by the support argument in Section~\ref{sec:cycle}. By Lemma~\ref{lem:branches} use a fixed number $s$ of branches padded by zero operators. Write $p_n>0$ for the success probability and put
\[
             R_{jn}c=p_n^{-1/2}K_{jn}(X\boxp c),\qquad c\in W .
\]
The normalizations imply
\begin{align}
       \sum_{j=1}^s R_{jn}\rho R_{jn}^*&\longrightarrow
                       \proj{Y}\otimes\sigma,\label{eq:jointlimit}\\
       \sum_{j=1}^s\tr(R_{jn}\rho R_{jn}^*)&=1 .
\end{align}
If $\eta>0$ is the smallest eigenvalue of $\rho$ on $W$, then
\[
                     \eta\sum_j\|R_{jn}\|_{\rm HS}^2\le1.
\]
Consequently a single further subsequence gives $R_{jn}\to R_j$ for every $j$ as maps on $W$. Passing to the limit in \eqref{eq:jointlimit} and using the range argument again yields
\[
             R_j c=Y\boxp B_j c,\qquad
             \sum_j B_j\rho B_j^*=\sigma .
\]
As in Proposition~\ref{prop:supportreturn}, there is a nonzero eigenvalue on the matrix space. The word, eigenvector and vectors $c_a$ of Section~\ref{sec:cycle} can now be chosen for the limiting operators.

For $0\le a<k$ use $p_n^{-1/2}K_{j_{a+1},n}$, including the fixed scalar $\lambda^{-1}$ on the last arrow. Call these product maps $F_{a,n}$. For each of the finitely many occupied inputs we have
\[
       F_{a,n}(X\boxp c_a)\longrightarrow
                              Y\boxp c_{a+1\bmod k}.
\]
Assemble their local factors into cyclic blocks exactly as in \eqref{eq:catdirect}. Cross terms from different labels vanish identically at every $n$. The resulting product map applied to $X\boxp C$ converges to $Y\boxp C$ because the sum over $a$ is finite. This gives the desired degeneration.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:cycle}]
Set $\sigma=\rho$ in Proposition~\ref{prop:limit}. For the converse, normalize the auxiliary tensor. An exact product transformation is implemented by local success filters as in Section~\ref{sec:format}. For a degeneration over $\C$ take a sequence of product images approaching the nonzero target. Discard any initial zero outputs, rescale the local operators to contractions and normalize the successful outcomes. Their projectors converge to the joint target. Partial trace gives convergence of the two marginals.
\end{proof}

The proof uses a fixed $\rho$ only to obtain a uniform positive lower bound on $W$ and a common domain for the limiting maps. This yields a uniform version once the support has been fixed.

\begin{corollary}\label{cor:uniformgap}
Suppose no pure catalytic degeneration from $X$ to $Y$ exists. Fix $W\subseteq U$ and $\eta>0$. Let $\rho,\sigma$ range over all density matrices with range $W$ and least eigenvalue on $W$ at least $\eta$. There is an $\epsilon>0$ such that every normalized successful output $\omega$ from $\proj{X}\otimes\rho$ satisfies
\[
  \max\left\{
     \|\omega_{\rm sys}-\proj{Y}\|_1,\,
     \|\omega_{\rm aux}-\sigma\|_1
      \right\}\ge\epsilon .
\]
Here the subscripts denote the two partial traces and $\|A\|_1=\tr\sqrt{A^*A}$.
\end{corollary}

\begin{proof}
Otherwise there are choices $\rho_n,\sigma_n$ and maps for which both errors tend to zero. The allowed operators on $W$ form a compact set, so take convergent subsequences with limits $\rho,\sigma$ still positive definite on $W$. The estimates in Proposition~\ref{prop:limit} hold uniformly. In \eqref{eq:jointlimit} the left side now uses $\rho_n$, and the limiting identity follows by joint continuity. The rest of the proof gives the excluded pure catalytic degeneration.
\end{proof}

\subsection{Auxiliaries spanned by product vectors}

The above results replace a mixed catalyst by a pure one. In one substantial class it can be removed altogether, even when the principal tensors have unequal local ranks.

\begin{proposition}\label{prop:productspan}
Under the exact or limiting return hypotheses of Theorem~\ref{th:cycle}, suppose $W$ is spanned by vectors that are products across the parties. Then $X\res Y$ or $X\degen Y$, respectively, without a catalyst.
\end{proposition}

\begin{proof}
In the exact proof or the limit proof there is a nonzero $B_j$ on $W$. By the spanning hypothesis there is a product vector $c\in W$ with $B_j c\ne0$. Choose a product covector on the auxiliary output with nonzero evaluation on $B_jc$, for instance a coordinate covector for a nonzero entry. Adjoining $c$ and applying this covector are product linear maps. Compose them with the selected branch, using the converging sequence of that branch in the limit case. The output is a nonzero multiple of $Y$ or converges to such a multiple. Remove the fixed scalar at one site.
\end{proof}

This includes full-rank states and all separable states. For the latter, a decomposition into a positive sum of product projections exhibits the required spanning family. Merely having one product vector in $W$ would not ensure that a nonzero branch survives on that vector.

\subsection{Why a fixed catalyst matters}

A dimension bound alone does not give the gap in Corollary~\ref{cor:uniformgap}. Let the local auxiliaries have the form $\C\ket{0}\oplus V'_i$, where $Y$ lies in $\bigotimes_i V'_i$. Inside their product let $u$ be the all-zero label vector and regard $Y$ as a vector in the other sector. Take
\[
            \rho_t=(1-t)\proj{u}+t\proj{Y},\qquad 0<t<1.
\]
On any unit input $X$, evaluate the system on a product covector nonzero on $X$, select the auxiliary $V'_i$ sectors at all parties, move those sectors to the output system and prepare the auxiliary vector $u$. After local rescaling this succeeds with positive probability proportional to $t$. The system output is exactly $\proj{Y}$, while the returned auxiliary state is at trace norm distance $2t$ from $\rho_t$.

These $\rho_t$ have the same two-dimensional range, but their smallest occupied eigenvalue tends to zero. Even varying pure auxiliaries can exhibit this effect if the occupied subspace moves. Replace $\rho_t$ by the projection onto $\sqrt{1-t}\,u+\sqrt t\,Y$. The identical filtering operation works and the auxiliary error is $2\sqrt t$. The mechanism uses a rare success event. It differs from the growing auxiliary spaces in entanglement embezzlement by local unitaries \cite{vDH}.

In particular the mixed-catalyst assertion of Theorem~\ref{th:main} for uniform networks already follows from Proposition~\ref{prop:uniform}. For arbitrary arities it remains to prove the algebraic statement in part~2.

\section{A canonical filtration}\label{sec:flags}

We prove Theorem~\ref{th:replacement} in the next three sections. The ground field $K$ is now algebraically closed of arbitrary characteristic. All orbit closures use the Zariski topology. Write
\[
       n_i=\dim U_i,\qquad d_i=\dim V_i,\qquad
       C\in\bigotimes_i U_i,\quad C\ne0.
\]
Let $X,Y\in\bigotimes_i V_i$ satisfy the stabilizer hypothesis of that theorem. A symmetry of $X$ is an element $(g_i)_i$ of $\prod_i\GL(V_i)$ fixing $X$ as a vector. We require the $K$-linear span of the projected set of $g_i$ to equal $\End(V_i)$ for each $i$. No passage to an infinitesimal stabilizer is involved.

\subsection{Weighted flags}

A rational weighted filtration of a vector space $U_i$ is specified by a basis with rational weights $a_{ij}$, $1\le j\le n_i$. Its intrinsic data are all subspaces
\[
       F_i^{\ge s}=\Span\{u_{ij}:a_{ij}\ge s\},\qquad s\in\Q .
\]
Write $F_i^{>s}$ for the span of the strictly higher weights. A basis exhibiting these subspaces is adapted. The tensor product filtration on $U=\bigotimes_i U_i$ is
\begin{equation}\label{eq:filtration}
      F^{\ge t} U=\sum_{\sum_i s_i\ge t}
                      \bigotimes_i F_i^{\ge s_i}.
\end{equation}
In adapted bases it is spanned by all words of total weight at least $t$. Thus
\[
        \mu_a(C)=\max\{t:C\in F^{\ge t}U\}
\]
is the minimum total weight of an occupied word in any adapted bases. It depends only on the filtrations.

Our optimization problem on weighted filtrations is
\begin{equation}\label{eq:norm}
          \|a\|^2=\sum_i\frac{1}{n_i}\sum_j a_{ij}^2,
              \qquad \mu_a(C)\ge1 .
\end{equation}
The normalization by $n_i$ makes the norm unchanged when a local space is repeated. This is a least-norm construction in the spirit of optimal one-parameter subgroups \cite{Kempf,BMRT}. We give its elementary proof, including the precise uniqueness needed below.

\begin{lemma}\label{lem:flags}
Problem \eqref{eq:norm} has a unique minimizing family of weighted filtrations. Its weights are nonnegative and $\mu_a(C)=1$. The family is carried to the minimizing family of the image under any local isomorphism.
\end{lemma}

\begin{proof}
Constant weights summing to one are feasible. In fixed bases the constraints are rational affine inequalities in the weights, one for each occupied word. Over the reals the feasible polyhedron is closed, and the positive definite norm is coercive, so its minimum is attained. The minimum lies in the relative interior of its smallest face. Along every direction of the affine hull of that face the derivative of the squared norm vanishes there. It is therefore the orthogonal projection of zero to the affine hull. Solving the rational linear equations for this projection shows the minimum is rational. Only finitely many patterns of occupied words are possible, even as the bases vary. Taking the least of the attained values over the realizable patterns proves existence.

Two flags on a single space admit a common adapted basis. To see this, enumerate the two flags increasingly as $A_j,B_k$, starting with zero and ending with the whole space. In $A_j\cap B_k$ choose a complement to
\[
      (A_{j-1}\cap B_k)+(A_j\cap B_{k-1}).
\]
By induction on $j+k$ the earlier complements indexed by the corresponding rectangle span this sum. Its two constituent subspaces intersect in $A_{j-1}\cap B_{k-1}$, so dimension addition shows that the complements in the entire rectangle give a direct decomposition of $A_j\cap B_k$. Take bases in these complements.

Apply this at each party to two optimizers. In common adapted bases the occupied words are identical for the two weight arrays. The average array is feasible because all the inequalities are linear. Strict convexity forces the arrays to agree, which is equality of all their filtration subspaces. Replacing negative weights by zero preserves feasibility and strictly reduces the norm if any such weights occur. If the least occupied weight were greater than one, division by it would decrease the norm. Finally a local isomorphism transports both the feasible set and the norm, so uniqueness gives equivariance.
\end{proof}

\subsection{Repetition by a symmetric tensor}

\begin{lemma}\label{lem:units}
A subspace of $V\otimes U$ invariant under $\End(V)\otimes 1$ is $V\otimes F$ for some subspace $F\subseteq U$.
\end{lemma}

\begin{proof}
Take a basis $(v_j)$ of $V$. Acting on $\sum_j v_j\otimes u_j$ by the matrix unit with row $k$ and column $j$ gives $v_k\otimes u_j$. The span of all coefficients $u_j$ occurring in the subspace gives the required $F$.
\end{proof}

\begin{proposition}\label{prop:repeat}
The minimizing flags of $X\boxp C$ are exactly
\[
                    V_i\otimes F_i^{\ge s}
\]
for the minimizing flags of $C$. The same holds for $Y\boxp C$.
\end{proposition}

\begin{proof}
Each symmetry of $X$ acts on the first factors of $X\boxp C$ and preserves the unique minimizing flags by Lemma~\ref{lem:flags}. The span hypothesis and Lemma~\ref{lem:units} make every step at party $i$ a repeated subspace of the indicated kind. The steps on $U_i$ are nested and give a filtration there.

For repeated filtrations use denominator $d_i n_i$ in \eqref{eq:norm}. Repeating each weight $d_i$ times leaves the norm unchanged. In a product basis a word of the product is occupied precisely when its two constituent words are occupied, so the least occupied weight equals $\mu_a(C)$ since $X\ne0$. Thus the minimum among repeated flags is precisely the original one. The minimizer among all flags has been shown to be repeated. The argument applies to $Y$ as well.
\end{proof}

\begin{example}[An unstable auxiliary tensor]\label{ex:W}
Consider three binary spaces and
\[
      C=u_1u_0u_0+u_0u_1u_0+u_0u_0u_1 ,
\]
where juxtaposition means tensor product. The local special linear subgroup $\operatorname{diag}(t,t^{-1})$ at all sites multiplies $C$ by $t$, so zero belongs to its orbit closure. The simultaneous diagonal action $\operatorname{diag}(t,t^{-2})$ fixes $C$. Its two distinct characters force the minimizing steps to be coordinate subspaces, even in positive characteristic since the field is infinite. Permuting the three sites leaves \eqref{eq:norm} unchanged and fixes $C$, so the two weights are the same at every site. Minimize $3(a_0^2+a_1^2)/2$ subject to $2a_0+a_1\ge1$. This gives $a_0=2/5$ and $a_1=1/5$. All three words survive in the weight-one quotient. This illustrates how one can keep a nonzero tensor while changing the group used for the closed-orbit argument.
\end{example}

\subsection{The graded image of a degeneration}

Let $a$ be the minimizer for $C$ and put
\[
        U_{is}=F_i^{\ge s}/F_i^{>s},\qquad
        \widehat U_i=\bigoplus_s U_{is}.
\]
Only the finitely many nonzero blocks are used. The tensor product filtration identifies the quotient at total weight one with
\[
        \bigoplus_{\sum_i s_i=1}\bigotimes_i U_{i s_i}
                    \ \subseteq\ \bigotimes_i\widehat U_i .
\]
Indeed the images of all words of weight one in adapted bases form a basis on both sides, and changes of lifts insert terms of strictly greater weight. Let $B=\bgr_1 C$ denote the class of $C$ in this space. It is nonzero by Lemma~\ref{lem:flags}. Write
\[
   L=\prod_{i,s}\GL(U_{is}),\qquad
   L'=\prod_{i,s}\GL(V_i\otimes U_{is}).
\]
These groups act block diagonally at every site.

\begin{proposition}\label{prop:graded}
If $X\boxp C\degen Y\boxp C$, then
\[
             Y\boxp B\in\cl{L'(X\boxp B)} .
\]
\end{proposition}

\begin{proof}
Write $G=\prod_i\GL(V_i\otimes U_i)$ and let $\mathcal P$ be the product of flag varieties of the minimizing types in Proposition~\ref{prop:repeat}, with weights held fixed. These varieties are projective, as seen by imposing the incidence relations in products of Grassmannians \cite{Shafa}. In the product of tensor space with $\mathcal P$ consider the closure of the $G$-orbit of the pair consisting of $X\boxp C$ and its minimizing flags.

Projection to the tensor space is closed by projectivity. It contains the orbit of $X\boxp C$ and therefore contains $Y\boxp C$. Choose limiting flags above the latter point. Incidence in filtration level at least one is closed. Indeed on the usual flag charts one has regular adapted frames obtained by eliminating entries against fixed nonzero minors. In such a frame all coordinates of weight less than one must vanish. Hence the limiting flags are feasible. Their norm is unchanged because the types and weights were held fixed. By Proposition~\ref{prop:repeat} this norm is already the minimum for $Y\boxp C$. Uniqueness identifies the limiting flags with the repeated minimizing flags of $C$.

On a flag chart containing that limiting pair, use frames agreeing at the limit with chosen splittings of the repeated flags. The operation of taking the weight-one coordinates on the incidence locus is regular in this chart. Each orbit pair in the chart is obtained by a change of basis carrying the source flags to its own flags, which induces invertible maps on all graded blocks. Its image in the weight-one quotient therefore belongs to $L'(X\boxp B)$. The limiting pair lies in the closure of the orbit pairs in this open chart. Continuity gives the claim.
\end{proof}

The use of optimality in this step is at the target. For arbitrary flags a limit may acquire different subspaces there, and the resulting graded tensor need not be the required $Y\boxp B$.

\section{The group on the graded pieces}\label{sec:character}

We construct a group for which the graded catalyst has a nonzero closed orbit in its orbit closure. It will be important that its defining character changes predictably under repetition.

\subsection{Affine invariant theory used below}

For a connected reductive group acting on a finite-dimensional vector space over $K$, we use separation by invariant polynomials and the Hilbert--Mumford criterion in its affine form \cite{GIT,Kempf,BMRT}. We recall the details of separation in arbitrary characteristic.

\begin{lemma}\label{lem:sep}
Two disjoint closed invariant sets for such an action can be separated by a polynomial invariant taking the values zero and one respectively. An orbit closure contains exactly one closed orbit.
\end{lemma}

\begin{proof}
For nonempty disjoint closed sets the affine Nullstellensatz gives a polynomial taking the two specified values. Its translates span a finite-dimensional module $M$ of polynomials since the degree is bounded under the linear action. All of $M$ vanishes on the first set and is constant on the second. Evaluation at any point of the second set therefore defines the same nonzero fixed vector in $M^*$. Haboush's geometric reductivity theorem \cite{Haboush} supplies a positive-degree homogeneous invariant polynomial on $M^*$ nonzero at that vector. Pull back by the equivariant evaluation map and divide by its value on the second set.

An algebraic group orbit is open in its closure and its boundary consists of orbits of strictly smaller dimension \cite{Borel}. Thus an orbit of least dimension in a given closure is closed. Invariants are constant throughout an orbit closure, so separation rules out two disjoint closed orbits in it.
\end{proof}

A cocharacter $\lambda:\Gm\to G$ is a homomorphism of algebraic groups from the multiplicative group. The expression $\lim_{t\to0}\lambda(t)z$ means extension of the orbit morphism to $t=0$ on the affine line. In a weight basis the limit exists when all occupied weights are nonnegative and equals zero when they are all positive. If a closed invariant subset $S$ meets the orbit closure, the affine relative Hilbert--Mumford theorem provides such a limit in $S$. We apply it here to the origin, and in Section~\ref{sec:closed} to a closed boundary.

\subsection{The determinant relation}

Let $s$ range over the weights of the optimal filtration at $i$. Take the primitive integral array $m_{is}$ proportional by one positive factor to $s/n_i$. That is, clear a common denominator in this rational array, then divide by the greatest common divisor of all its entries. At least one entry is positive, and all are nonnegative. Set
\begin{equation}\label{eq:char}
       \chi(g)=\prod_{i,s}\det(g_{is})^{m_{is}},\qquad
       H=\ker(\chi:L\to\Gm).
\end{equation}
For $L'$ take the primitive integral array $m'_{is}$ proportional to $s/(d_i n_i)$ and define $\chi',H'$ accordingly.

\begin{lemma}\label{lem:relation}
The groups $H$ and $H'$ are connected reductive. The repetition homomorphism
\[
     \iota:L\res L',\qquad (g_{is})\longmapsto
                            (1_{V_i}\otimes g_{is})
\]
takes $H$ into $H'$. For a cocharacter $b$ of $L$, $\iota\circ b$ lies in $H'$ if and only if $b$ lies in $H$.
\end{lemma}

\begin{proof}
Each determinant map from a product of general linear groups to the product torus has a section by diagonal matrices with one variable entry per block. Its kernel is a product of special linear groups. A primitive integral relation on the torus has a connected subtorus as kernel, since the primitive vector extends to a lattice basis. Thus each group in question is connected, with semisimple kernel and torus quotient. Its connected normal unipotent radical maps trivially into the torus and must then be trivial in the semisimple kernel.

The determinant of $1_{V_i}\otimes g_{is}$ is $\det(g_{is})^{d_i}$. The integral array $(d_i m'_{is})$ is a positive rational multiple of the primitive array $(m_{is})$, hence a positive integer multiple, say $h$. Indeed an integral linear combination of the $m_{is}$ is one. Thus $\chi'\circ\iota=\chi^h$. On a cocharacter this means multiplying an integer by $h$, which reflects vanishing in every characteristic.
\end{proof}

A general element of $L$ with $\chi(g)^h=1$ need not belong to $H$. Only the assertion for cocharacters and the forward inclusion for group elements are used below.

\subsection{Semistability of the leading tensor}

\begin{proposition}\label{prop:ss}
The origin is outside $\cl{HB}$. There exists $C_0\ne0$ in this closure such that $HC_0$ is closed.
\end{proposition}

\begin{proof}
Suppose instead that $0\in\cl{HB}$. Choose a cocharacter $b$ of $H$ taking $B$ to zero. Diagonalize it in each graded block and lift the resulting bases using a splitting of the original filtration of $C$. Write $b_{ij}$ for its integral weights in these bases. In the rational inner product of \eqref{eq:norm} the character relation gives
\begin{equation}\label{eq:perp}
        \langle a,b\rangle
          =\sum_i\frac1{n_i}\sum_j a_{ij}b_{ij}=0 .
\end{equation}
Indeed on block $(i,s)$ each $a_{ij}=s$, and the sum of the $b_{ij}$ on that block is the exponent of its determinant character on $b$.

Since the cocharacter takes $B$ to zero, the least $b$-weight $\delta$ on the occupied words of $B$ is positive. In the lifted bases these words are precisely the occupied words of $C$ of $a$-weight one. For a sufficiently small positive rational $\epsilon$, the perturbed weights
\[
                        \frac{a+\epsilon b}{1+\epsilon\delta}
\]
are feasible for $C$. Indeed every weight-one word has new weight at least one. For each higher word with old weight $w>1$ and $b$-weight $v$, the required inequality is $w-1\ge\epsilon(\delta-v)$. Finitely many such constraints retain positive slack for small $\epsilon$. By \eqref{eq:perp} the new norm squared is
\[
        \frac{\|a\|^2+\epsilon^2\|b\|^2}{(1+\epsilon\delta)^2}
                < \|a\|^2
\]
for all sufficiently small positive $\epsilon$, since $\|a\|>0$. This contradicts the minimizing property. Lemma~\ref{lem:sep} now gives the desired nonzero closed orbit.
\end{proof}

The tensor $C_0$ is on $\bigotimes_i\widehat U_i$, with the same local dimensions as $C$. Choosing splittings identifies these spaces with $U_i$. The next step deals with the fact that a larger group acts on $X\boxp C_0$ than the image of $H$ under repetition.

\section{Closed orbits after repetition}\label{sec:closed}

We specify the form of relative optimality that will be used. For a linear action of a connected reductive group $J$ over an algebraically closed field, let $z$ lie outside a closed invariant subset $S$ meeting $\cl{Jz}$. Fix a conjugation-invariant norm on cocharacters coming from a positive definite integral form on the cocharacter lattice of a maximal torus. The optimal cocharacter theorem of Kempf and its relative formulation in Bate, Martin, R\"ohrle and Tange \cite{Kempf,BMRT} have the following consequences.
\begin{enumerate}
\item There is a nonempty set of indivisible optimal cocharacters taking $z$ to $S$ in the limit.
\item They have the same parabolic $P_\lambda$ in $J$ and are conjugate under its unipotent radical. Here
\[
    P_\lambda=\{u\in J:\lim_{t\to0}\lambda(t)u\lambda(t)^{-1}
                                     \text{ exists in }J\}.
\]
\item A linear automorphism normalizing $J$, fixing $z$, preserving $S$ and preserving the norm under conjugation carries optimal cocharacters to optimal cocharacters.
\end{enumerate}
For the first two statements use the singleton case of \cite[Definition~4.2 and Theorem~4.5]{BMRT} and relative Hilbert--Mumford. For the last statement, optimality maximizes the order of contact with $S$ divided by the norm, among cocharacters with an existing limit. The order is the order at zero of the pulled-back ideal of $S$ along $t\mapsto\lambda(t)z$. A linear automorphism as stated preserves this ideal and conjugates the curves, so it preserves the optimization even if it is outside $J$. This use of symmetry is related to the closed-orbit tests of Derksen and Makam \cite{DM}.

\subsection{Why an optimal limit must repeat}

\begin{proposition}\label{prop:polystable}
For $C_0$ chosen in Proposition~\ref{prop:ss}, both
\[
                  H'(X\boxp C_0),\qquad H'(Y\boxp C_0)
\]
are closed orbits.
\end{proposition}

\begin{proof}
Write $Z=X\boxp C_0$ and suppose its $H'$-orbit fails to be closed. Its boundary
\[
                  S=\cl{H'Z}\setminus H'Z
\]
is then nonempty, closed and invariant. Use the norm whose square is the sum of squares of all cocharacter weights in all ambient blocks $V_i\otimes U_{is}$. This restricts to a positive definite integral form on any maximal torus of $H'$ and is invariant under $L'$-conjugation. Choose an optimal cocharacter $\lambda$ of $H'$ taking $Z$ to $S$.

A symmetry $(g_i)$ of $X$, acting on the first factor of each block, is an element of $L'$ normalizing $H'$ because $H'$ is the kernel of a character. It fixes $Z$, hence preserves the orbit and its boundary. Conjugating $\lambda$ by this symmetry gives another optimal cocharacter. Thus the conjugate also arises by conjugation with an element of $P_\lambda\subseteq H'$.

In each block, every element of $P_\lambda$ preserves the descending weight flags of $\lambda$. Indeed the matrix entry from weight $p$ to weight $q$ is multiplied by $t^{q-p}$ under conjugation by $\lambda(t)$. Existence of the limit forces it to vanish for $q<p$. It follows that the weight flags of each conjugate optimal cocharacter are the same as those of $\lambda$. Conjugation by the symmetry sends those flags to their images under the symmetry. Hence every step of every weight flag in block $(i,s)$ is invariant under the projected symmetries acting on $V_i$. By the span hypothesis and Lemma~\ref{lem:units}, it is of the form
\[
                         V_i\otimes F_{is}^{\ge p}.
\]

Choose splittings of these flags on $U_{is}$ and repeat them. The associated cocharacter $\lambda'$ on the larger blocks has precisely the same weighted flags as $\lambda$. It has the form $\iota\circ b$ with $b$ a cocharacter of $L$. The block weight multiplicities have not changed, so $\lambda'$ still lies in $H'$, and Lemma~\ref{lem:relation} gives $b$ in $H$.

We check that changing the splittings preserves the boundary condition. There is a blockwise map $u$ taking the original weight spaces to the chosen new ones and inducing the identity on each successive quotient. Construct it on each original weight space by the unique lift of its graded coordinates into the new space of that weight. It is triangular with identity diagonal blocks, so lies in $H'$ and satisfies $\lambda'=u\lambda u^{-1}$. All off-diagonal entries of $u^{-1}$ strictly raise weights, whence
\[
     \lim_{t\to0}\lambda(t)u^{-1}\lambda(t)^{-1}=1.
\]
It follows by multiplication that
\[
            \lim_{t\to0}\lambda'(t)Z
                    =u\lim_{t\to0}\lambda(t)Z\in S.
\]

On the other hand $\lambda'(t)Z=X\boxp b(t)C_0$. Tensoring with the fixed nonzero $X$ admits a linear left inverse by contracting against a covector taking value one on $X$. Existence of the displayed limit therefore implies existence of $\lim_{t\to0}b(t)C_0$. This limit belongs to $HC_0$ by closedness. Repeating the element of $H$ realizing it gives an element of $H'$ by Lemma~\ref{lem:relation}. Thus the repeated limit lies in $H'Z$, contrary to membership in $S$. This proves the result for $X$. The proof for $Y$ uses its own projected symmetries.
\end{proof}

\subsection{Removing the scalar ambiguity}

Passing from $L'$ to $H'$ could lose an overall scalar. We give a closedness argument that works also for inseparable power maps.

\begin{lemma}\label{lem:scalar}
Suppose $P,Q$ lie in the graded tensor space, $Q\in\cl{L'P}$ and $0\notin\cl{H'Q}$. Then for some $c\in K^\times$ one has $c^{-1}Q\in\cl{H'P}$.
\end{lemma}

\begin{proof}
Choose a site $i$ at which some $m'_{is}>0$. The subgroup acting by a common scalar $a$ on all blocks at this one site acts by the scalar $a$ on the tensor and has character
\[
            a^{\sum_s m'_{is} d_i\dim U_{is}} .
\]
The exponent is positive. This power map is surjective on $K^\times$ since $K$ is algebraically closed. Consequently $L'P=K^\times H'P$.

Separate $\cl{H'Q}$ from the origin by Lemma~\ref{lem:sep}. Since the action is linear, each homogeneous component of an invariant polynomial is invariant. Choose an invariant $f$ of positive degree $m$ with $f(Q)\ne0$ by taking such a component of a separator vanishing at zero. Then $f(P)\ne0$, otherwise $f$ vanishes on $L'P$ and hence at $Q$.

On the principal open set $\{z:f(z)\ne0\}$ consider the condition
\begin{equation}\label{eq:finitecover}
    \exists c\in K^\times,\qquad
        c^m=f(z)/f(P),\qquad c^{-1}z\in\cl{H'P}.
\end{equation}
Adjoining $c$ by the monic equation gives a finite morphism. The element $c$ is a unit on this cover, so the last membership condition is closed there. Finite morphisms are closed \cite{Shafa}, and hence \eqref{eq:finitecover} is closed on the open set. It contains the whole $L'$-orbit of $P$ by homogeneity, so contains $Q$ as well. This uses no choice of a regular branch of an $m$th root.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:replacement}]
Put $P=X\boxp B$ and $Q=Y\boxp B$. Proposition~\ref{prop:graded} gives $Q\in\cl{L'P}$. Since $C_0\in\cl{HB}$ and $\iota(H)\subseteq H'$, the two $H'$-orbit closures of $P,Q$ contain, respectively, $X\boxp C_0$ and $Y\boxp C_0$. These latter orbits are closed by Proposition~\ref{prop:polystable} and nonzero. By uniqueness of the closed orbit, zero belongs to neither closure.

Apply Lemma~\ref{lem:scalar}. The closure of $H'(c^{-1}Q)$ is contained in $\cl{H'P}$, and its closed orbit is the orbit through $c^{-1}(Y\boxp C_0)$. It must coincide with the closed orbit through $X\boxp C_0$. Restoring the scalar at one site and identifying the graded spaces by splittings gives the claimed local isomorphism.
\end{proof}

\subsection{Consequences for networks}

\begin{lemma}\label{lem:networkspan}
Over an algebraically closed field every network $X(D)$ satisfies the stabilizer span hypothesis of Theorem~\ref{th:replacement}.
\end{lemma}

\begin{proof}
Fix a site and one of its incident edges. An invertible diagonal matrix on the edge register there can be offset by its inverse on the same edge at any other incident site. Simultaneous permutation matrices on this edge also preserve the tensor. In the projection to the fixed site the diagonals span the diagonal algebra because the field is infinite. Together with the permutations they generate every matrix unit, and the linear span of a group is an algebra. Different edge registers at the site can be treated independently, giving all products of matrix units. For a one-dimensional site the identity suffices.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
By Lemma~\ref{lem:balance} condition \eqref{eq:budget} forces the local dimensions of the two concise network tensors to agree under the proposed catalytic degeneration. Identify the local spaces. By Lemma~\ref{lem:networkspan} and Theorem~\ref{th:replacement} there is a nonzero replacement giving an isomorphism. Corollary~\ref{cor:common} now gives $D=E$. This proves part~2. Apply Theorem~\ref{th:cycle} over $\C$ to get part~3. The exact statement over the original field was proved in Section~\ref{sec:tests}.
\end{proof}

\begin{corollary}\label{cor:collapse}
For complex unit states $X,Y$ of the same format with the stabilizer span property, the following existential statements are equivalent.
\begin{enumerate}
\item A fixed finite mixed catalyst permits limiting stochastic separable conversion from $X$ to $Y$.
\item A finite pure catalyst permits local isomorphism between the products.
\item Some finite pure catalyst permits exact stochastic LOCC conversion in both directions.
\end{enumerate}
If the first statement uses a catalyst of rank $r$ and local dimensions $u_i$, the second and third can be realized with local dimensions at most $r^2u_i$.
\end{corollary}

\begin{proof}
Combine Theorems~\ref{th:cycle} and \ref{th:replacement}. The replacement preserves the format of the pure catalyst. Local invertibles and their inverses can be implemented as success filters, and an exact transformation is also a constant limiting sequence.
\end{proof}

Corollary~\ref{cor:uniformgap} applies in particular to every pair of distinct balanced networks. It gives a positive error lower bound for each fixed borrowed state without any assumed lower bound on success probability. The proof supplies no numerical estimate on that error.

\section{Cancelling a common network}\label{sec:cancel}

We reverse the role of the network. The common tensor is now a product of placed diagonals. The principal tensors can be arbitrary. In this section and the next we work over any field $K$ and use exact equalities of tensors, without projectivization.

\begin{theorem}\label{th:cancel}
If $N$ is a network, then for tensors $T,U$ on the same local spaces,
\[
                  T\boxp N\liso U\boxp N
                         \quad\Longleftrightarrow\quad T\liso U .
\]
\end{theorem}

We retain determinant information in the proof to allow a sharper conclusion in Section~\ref{sec:det}. Neither principal tensor needs any symmetry hypothesis.

\subsection{One share with fixed spectator maps}

It suffices for cancellation to treat one share $\Delta_e(r)$ at a time. Here $|e|\ge2$ and $r\ge2$. Call the parties in $e$ active. The other parties are spectators. Given an isomorphism after adjoining the share, fix its spectator matrices and first apply them to $T$. Denote this new source by $T'$. They commute with all active maps. The problem is now to compare $T'$ with $U$ by acting only at the active parties. We can regard the tensor product of the spectator spaces as one fixed vector space $S$.

Assume first that the tensors are concise. The determinant tuples of the active automorphisms of $T'$ form a subgroup
\[
             H_e\subseteq (K^\times)^e.
\]
Because the spectator maps are invertible and commute with all active actions, this is also the group for $T$. When an active isomorphism exists, the tuples of all active isomorphisms from $T'$ to $U$ form a coset $tH_e$ by composition. The same observation holds for the tensors after adjoining a share.

\begin{proposition}\label{prop:active}
An active isomorphism exists after adjoining $\Delta_e(r)$ if and only if it existed before. If $|e|$ is even or $\operatorname{char}K=2$, the active determinant coset after adjoining the share is exactly
\begin{equation}\label{eq:active}
                              t^r H_e ,
\end{equation}
where powers of tuples are taken coordinatewise.
\end{proposition}

The share replaces each active space by a direct sum of $r$ copies. All occupied components have the same copy index at every active site. On all sites outside $e$ the spectator coefficient space remains unchanged. We give the two cases of Proposition~\ref{prop:active} separately.

\subsection{Two active parties}

Choose a basis of $S$. Each of the coefficients of $T'$ is a tensor in $V_1\otimes V_2$, viewed as a map $V_1^*\to V_2$. This is a representation of a two-vertex quiver with one arrow per coefficient, all arrows directed from the first vertex to the second. An active change of basis $(g_1,g_2)$ acts on the matrices by $A\mapsto g_2 A g_1^{\mathsf t}$. Thus an isomorphism of the representations uses the vertex maps $(g_1^{-\mathsf t},g_2)$. Adjoining the diagonal gives the direct sum of $r$ copies of the representation.

By the Krull--Schmidt theorem \cite{Krause}, equality of the multiplicities in two such repeated direct sums implies equality before repetition. For completeness, the relevant finite-dimensional argument is as follows. Splitting into nonzero summands must terminate by dimension. For an endomorphism $f$ of an indecomposable representation, sufficiently high powers give a direct decomposition into stabilized kernel and image, since this holds at both vertices and commutes with every arrow. Thus $f$ is either invertible or nilpotent. If $f$ is a nonunit, $gf$ cannot be invertible for any $g$, by finite dimensionality. Hence $1-gf$ is always invertible. The radical criterion gives that the nonunits are the Jacobson radical \cite{Lam}.

Now project a fixed indecomposable summand of one decomposition through the summands of the other decomposition and back to itself. The resulting endomorphisms sum to its identity. At least one term is invertible since the nonunits form an ideal. Projection to the corresponding target summand is a split injection and therefore an isomorphism by indecomposability. The source summand can replace that target summand in the second decomposition, as projection along its complement is an isomorphism. Pass to the quotient and proceed by induction. This proves uniqueness including multiplicities.

We also need the determinant image of the repeated stabilizer. Write $A$ for the finite-dimensional endomorphism algebra of the original representation. The repeated automorphism group in vertex coordinates is $\GL_r(A)$.

\begin{lemma}\label{lem:pivot}
For a finite-dimensional unital $K$-algebra $A$, the group $\GL_r(A)$ is generated by elementary off-diagonal transvections and diagonal matrices with units on the diagonal.
\end{lemma}

\begin{proof}
It suffices to make the first entry of the first column a unit by adding left multiples of the other entries. Indeed a unit pivot can be normalized by a diagonal matrix, the rest of its column cleared by row operations, and the rest of its row by column operations. The smaller square block is invertible and induction finishes the proof.

Reduce the first column $(a_1,\ldots,a_r)^{\mathsf t}$ modulo the radical. By Artin--Wedderburn the quotient is a finite product of matrix algebras over division rings \cite{Lam}. Work in one such factor, viewing its entries as endomorphisms of a finite-dimensional right vector space $V$ over the division ring. The column is injective because it has a left inverse. Consequently the column $L$ of the last $r-1$ entries is injective on $\ker a_1$.

Take a complement $D$ of $\im a_1$ in $V$. Its dimension equals $\dim\ker a_1$. Choose a row map $Y:V^{r-1}\to D$ restricting to an isomorphism $L(\ker a_1)\to D$ by extension on a complement. If $(a_1+YL)v=0$, projection along $D$ gives $a_1v=0$, and injectivity on the kernel gives $v=0$. Thus $a_1+YL$ is invertible. Combine the row choices in the product quotient and lift the entries to $A$. An element invertible modulo the radical is a unit, so the corresponding row operations give the required pivot.
\end{proof}

Every elementary transvection induces block triangular maps with identity diagonal blocks at both vertices and hence determinant one. A diagonal unit contributes a product of original determinant tuples. Passage from the first vertex to the first party simply inverts that determinant. Conversely putting an original automorphism on just one copy realizes every tuple in $H_e$. Thus the repeated active stabilizer still has determinant group $H_e$. Repeating one active isomorphism on every copy gives the representative $t^r$. This proves Proposition~\ref{prop:active} for a pair.

\subsection{At least three active parties}

We use a relative version of the center of a multilinear form \cite{HLYZ}. Here the spectator coefficient space is kept pointwise fixed. Put
\[
   A_e(T')=\{(a_i)_{i\in e}: a_i\in\End(V_i),\
                      (a_i)_i T'=(a_j)_j T'\text{ for all }i,j\in e\},
\]
where $(a_i)_i$ in the equality denotes action in the single indicated slot. For readability we now write this action simply as $a_iT'$.

\begin{lemma}\label{lem:center}
For $|e|\ge3$ and $T'$ concise on the active sites, $A_e(T')$ is a commutative unital algebra under coordinatewise multiplication. Its primitive idempotents give a canonical direct sum decomposition on the active sites, up to ordering, with spectators unchanged.
\end{lemma}

\begin{proof}
For two elements $a,b$ and distinct $i,j,k$ of $e$, transfer an operator between slots on $T'$ and commute operators acting on distinct slots to obtain
\begin{align*}
 a_i b_i T'&=a_i b_j T'=b_j a_k T'\\
            &=a_k b_j T'=a_k b_i T'=b_i a_i T'.
\end{align*}
Concision at $i$ gives $a_i b_i=b_i a_i$. Also $a_i b_i T'=b_j a_i T'=b_j a_j T'=a_j b_j T'$, proving closure. The identity belongs to the algebra.

Write the identity as a sum of pairwise orthogonal primitive idempotents $p_b$. This is possible by repeated splitting in a finite-dimensional commutative algebra, and any two such decompositions agree up to order by multiplying them to obtain a common refinement. Each $p_b$ gives subspaces $V_{ib}=\im(p_b)_i$ at the active sites. A nonzero idempotent has nonzero components everywhere, since a zero action at one site transfers to every other and concision applies.

Expand $T'$ in these subspaces. A component carrying different idempotent labels at two sites vanishes by transferring one projection to the other site, where their product is zero. Thus
\[
           T'=\sum_b T'_b,\qquad
           T'_b\in\left(\bigotimes_{i\in e}V_{ib}\right)\otimes S .
\]
Every block is concise on its active spaces by concision of $T'$. The transfer algebra of a block is the corresponding corner of $A_e(T')$. Restriction gives one inclusion and extending the operators by zero gives the other. Finally any active isomorphism conjugates the transfer algebras and hence matches the primitive blocks. Conversely a matching by active isomorphisms gives their direct sum on the active spaces.
\end{proof}

The projections onto the $r$ copies after adjoining $\Delta_e(r)$ belong to the new transfer algebra. Each corner is the original algebra. Lemma~\ref{lem:center} thus shows that every isomorphism type of primitive block occurs with its multiplicity multiplied by $r$. Cancelling these positive integer multiplicities proves reflection of active isomorphism.

For each original primitive block $b$ define the sign tuple
\[
                    s_b=\big((-1)^{\dim V_{ib}}\big)_{i\in e}.
\]
The repeated active stabilizer has determinant image exactly
\begin{equation}\label{eq:sign}
                 H_e\cdot\langle s_b:b\text{ primitive}\rangle .
\end{equation}
Indeed putting an automorphism on a single copy realizes $H_e$, and swapping two copies of block $b$ realizes $s_b$. Conversely, identify all blocks of each type with one model via active isomorphisms. Conjugation by the change of identifications leaves determinants unchanged. Every stabilizer permutes identical model blocks and acts within them. An internal automorphism extends by the identity to an original copy and gives a tuple in $H_e$. The permutations are products of transpositions with the signs displayed in \eqref{eq:sign}.

If $|e|$ is even, negating every active slot of a single primitive block fixes the block and already realizes $s_b$ in $H_e$. In characteristic two every sign is trivial. Translating \eqref{eq:sign} by a repeated active isomorphism proves \eqref{eq:active} and completes Proposition~\ref{prop:active}. In fact whenever one active dimension of a block is even, negate all its odd-dimensional slots and if necessary one even-dimensional slot to make the number of negations even. This realizes the same sign tuple. Only a block with all active dimensions odd and odd arity can introduce a new sign.

\begin{proof}[Proof of Theorem~\ref{th:cancel}]
For concise tensors, take any local isomorphism after adjoining a single share. Apply its spectator maps and use Proposition~\ref{prop:active} to obtain the remaining active maps before adjoining the share. Remove all shares in reverse order.

For nonzero tensors with deficient supports, a local isomorphism after adjoining $N$ forces matching support dimensions before adjoining $N$ by Lemma~\ref{lem:balance}. Moreover the enlarged supports are exactly the original supports tensored with the full new registers. Restrict the isomorphism to them and use the concise case. An isomorphism on equally sized supports extends to the ambient spaces by choosing isomorphisms of complementary spaces. The converse follows by tensoring with identities. A zero tensor can be equivalent only to zero, which covers the remaining case.
\end{proof}

\section{Determinant-one cancellation}\label{sec:det}

Local special linear equivalence, denoted $\liso_{\SL}$, means exact equality after applying a map of determinant one at each site. For an ordered network $N$ set
\[
              p(N)=\prod_{e}D_e.
\]
Repeated edges can be counted separately. We call $N$ even if every nontrivial share is on an even number of sites. The empty product has $p(N)=1$ and is even. All determinant comparisons use the same ordered bases on the two enlarged sides.

\begin{theorem}\label{th:det}
Let $N,M$ be even networks on $I$ with $\gcd(p(N),p(M))=1$. Then for tensors of any common format over any field,
\begin{align*}
 T\liso_{\SL}U \quad\Longleftrightarrow\quad&
 T\boxp N\liso_{\SL} U\boxp N\\
 &\text{and}\quad T\boxp M\liso_{\SL} U\boxp M .
\end{align*}
In characteristic two both parity restrictions can be dropped. Over $\FF_q$, a fixed $N$ preserves and reflects special linear equivalence in every common input format if and only if
\[
        \gcd(p(N),q-1)=1
        \quad\text{and}\quad
        \big(q\ \text{is even or }N\ \text{is even}\big).
\]
\end{theorem}

\subsection{Transporting determinant classes}

For concise $T$ let $H(T)$ be the subgroup of $(K^\times)^I$ formed by determinant tuples of all its local automorphisms. When $T\liso U$, all isomorphism tuples form one coset $tH(T)$. Write $[t]$ for the class in $(K^\times)^I/H(T)$. It is trivial exactly when $T\liso_{\SL}U$.

Consider one step with share $\Delta_e(r)$ and put $T_+=T\boxp\Delta_e(r)$, $U_+=U\boxp\Delta_e(r)$. Define commuting endomorphisms $D,D'$ of the determinant torus on its $K$-points by
\[
  D(v)_i=\begin{cases}v_i^r&i\in e,\\ v_i&i\notin e,\end{cases}
 \quad
  D'(v)_i=\begin{cases}v_i&i\in e,\\ v_i^r&i\notin e.\end{cases}
\]
Their composition is the $r$th power map. Repeating a given tuple of maps transforms its determinants by $D$. An arbitrary isomorphism of the enlarged tensors can mix the new registers, so its determinants require further analysis.

\begin{lemma}\label{lem:detclass}
For a share of even arity or in characteristic two, $D'$ gives a homomorphism
\[
   (K^\times)^I/H(T_+)\res (K^\times)^I/H(T)
\]
taking the enlarged isomorphism class of determinant tuples to $[t]^r$.
\end{lemma}

\begin{proof}
Fix an isomorphism after adjoining the share and keep its spectator maps. Proposition~\ref{prop:active} supplies an isomorphism before the step with these same spectator maps. Denote its determinant tuple by $v$. The fixed-spectator formula \eqref{eq:active} shows that the enlarged determinant tuple has the form $D(v)h$ for $h\in H_e$, extended by ones on the spectators. In particular $h\in H(T)$. Thus
\[
                 D'(D(v)h)=v^r h\in t^r H(T).
\]
Applied to the case $T=U$, the same statement gives $D'(H(T_+))\subseteq H(T)$, ensuring the homomorphism is well defined.
\end{proof}

\begin{proposition}\label{prop:pullback}
For an even network $N$ or in characteristic two,
\[
     T\boxp N\liso_{\SL} U\boxp N
         \quad\Longrightarrow\quad
     T\liso U\quad\text{and}\quad [t]^{p(N)}=1
\]
for concise tensors. For nonzero tensors of possibly deficient support the statement holds with the class on full sites defined below.
\end{proposition}

\begin{proof}
Use Theorem~\ref{th:cancel} for the underlying general linear isomorphism. In the concise case pull the trivial class successively back through Lemma~\ref{lem:detclass} in reverse order. Each step multiplies the exponent by its share dimension.

For nonzero tensors the support dimensions must agree. Choose bases in both systems of supports, retaining the original ambient bases at full sites. At a deficient site any isomorphism of supports can be extended to the ambient spaces with arbitrarily prescribed nonzero determinant by scaling one complementary coordinate. Thus the obstruction is exactly the class of the support isomorphism tuple projected to the full sites modulo the projection of the support stabilizer group. The set of full sites is unchanged by adjoining any share because supports and ambient spaces grow by the same local factors. Both $D,D'$ commute with coordinate projection. The proof of Lemma~\ref{lem:detclass} therefore applies after projection at every step.
\end{proof}

\subsection{Sufficiency and sharpness}

\begin{proof}[Proof of Theorem~\ref{th:det}]
Tensoring a determinant-one map with an identity preserves determinant one. For reflection using two networks, apply Proposition~\ref{prop:pullback} to each. The same original class $[t]$ has both $p(N)$th and $p(M)$th powers trivial. B\'ezout's identity implies $[t]=1$. No compatibility of the two enlarged witnesses has been assumed. Over $\FF_q$ the determinant quotient has exponent dividing $q-1$. The same argument gives sufficiency under the stated hypotheses for one network. Zero tensors pose no additional condition.

For necessity take all the original local dimensions to be one. The only local special linear map is the identity. If a prime $\ell$ divides both $p(N)$ and $q-1$, choose $\lambda\in\FF_q^\times$ of order $\ell$ and a share whose dimension is divisible by $\ell$. The scalars $1$ and $\lambda$ are inequivalent on the original spaces. Multiplying the enlarged space at one incident site by $\lambda$ has determinant one since its dimension is divisible by $\ell$. This map carries $N$ to $\lambda N$.

Suppose instead that $q$ is odd and an odd edge of dimension $r>1$ occurs. Use the scalars $1,-1$. For even $r$ act on every active register of this share by $-1_r$, the negative identity. For odd $r$ use $-P$ on every active register, where $P$ is a fixed transposition matrix of size $r$. In both cases all determinants are one. The simultaneous permutation preserves the diagonal, while the odd number of minus signs negates it. Tensoring with identities on the other registers preserves these determinant conditions. The enlarged tensors are therefore special linearly equivalent even though their originals differ.
\end{proof}

For example, a common pair share of any fixed dimension always cancels for general local isomorphisms. For special linear equivalence over $\FF_7$ a pair share of dimension two already loses the distinction between the scalars $1$ and $-1$. Testing also with a pair share of dimension three restores reflection by coprimality. Over $\FF_5$, a triple share of dimension three fails the single-share criterion despite being coprime to four. The transposition in the proof exhibits the separate parity obstruction.

\section{Many networks with identical ranks}\label{sec:design}

The examples of Section~\ref{sec:cuts} have equal ranks but differ by a relabelling. We now give a family in which all ranks still agree and the isomorphism types can distinguish arbitrary simple graphs. The construction uses group-divisible designs. For the broader context of combinatorial isomorphism problems see Colbourn and Colbourn \cite{Colbourn}. The rank argument specializes the four-group situation of Henry \cite[version~2, Theorem~2]{Henry} and follows directly from a single cut.

A four-group triple design of type $m^4$ and index $m$ consists of four groups of $m$ points and a set of distinct triples called blocks. Each block meets three groups. Each pair from distinct groups belongs to exactly $m$ blocks. For a design $\mathcal D$ write $T_q(\mathcal D)$ for its GHZ network with a dimension-$q$ share on every block, $q\ge2$.

\begin{theorem}\label{th:design}
For every simple graph $G$ on $n\ge3$ vertices there is such a design $\mathcal D(G)$ with $m=12n+2$. At fixed $n$ the associated tensors have the following properties.
\begin{enumerate}
\item They have the same labelled cut ranks, and their ordinary, border and asymptotic ranks are all $q^{2m^3}$ over every field.
\item Two are locally isomorphic after some permutation of the parties if and only if the original graphs are isomorphic.
\item The criterion in part~2 is unchanged if a catalytic degeneration is allowed over an algebraic closure after identifying the parties. Over $\C$ it is also unchanged for limiting stochastic separable conversion with a fixed finite mixed catalyst after that identification.
\end{enumerate}
\end{theorem}

Here border rank means the least number of simple tensors whose sums have the given tensor in their Zariski closure over an algebraic closure of the field. Asymptotic rank is the limit of the $k$th roots of the ordinary ranks of grouped powers. In this example the roots are constant. As always the catalyst is attached on both sides \emph{after} a common identification of sites. Permuting an asymmetric catalyst on one side alone is a different comparison.

\subsection{An incidence construction}

Set $N=6n+1$, so $m=2N$. For the adjacency matrix $P$ of $G$, form a symmetric zero-one matrix $A$ of size $N$ by adding zero rows and columns to the matrix
\begin{equation}\label{eq:graph}
                \begin{pmatrix}
                     P&I_n&J\\
                     I_n&I_n&0\\
                     J&0&0
                \end{pmatrix}.
\end{equation}
The displayed blocks have size $n$ and $J$ is all ones. Form the sign matrix $B_{ij}=1-2A_{ij}$.

Inside each of the groups $X,Y,Z,W$ label the points by $[N]\times\{+1,-1\}$. For three points in $X,Y,Z$, say $(i,\sigma),(j,\tau),(k,\upsilon)$ respectively, put the triple in the design precisely when
\begin{equation}\label{eq:signed}
                         \sigma\tau\upsilon=B_{ij}.
\end{equation}
For each other triple of groups require the product of the signs to be $+1$. All sign conditions are on integer labels and remain the same when the eventual tensor field has characteristic two.

For any cross-group pair, in either remaining group each of its $N$ possible indices admits exactly one completing sign. This holds even when the completing index occurs on the right of \eqref{eq:signed}. The total number of completions is $2N=m$, as required. Each group triple contributes $m^3/2$ blocks, making $2m^3$ in total. A graph isomorphism induces a design isomorphism by permuting the indices on each of the three active blocks of \eqref{eq:graph} simultaneously on both axes. The padding and signs may be left fixed.

\subsection{Recognizing the graph without marked groups}

A design isomorphism gives a local tensor isomorphism after the corresponding permutation by reindexing all edge registers. Conversely a local tensor isomorphism after identification gives equality of all parameters by Corollary~\ref{cor:common}. Thus it suffices to show that an abstract design isomorphism preserves the graph up to relabelling.

First, pairs with zero codegree are precisely distinct points of the same group, so the groups are determined as an unordered partition. For a choice of three groups write its signed incidence array with $+1$ on blocks and $-1$ on nonblocks. In each of its three directions, fix a point and consider the resulting matrix slice. Two points in that direction are equivalent if their slices agree up to an overall sign. This relation is unchanged by independent relabelling of all the groups.

For each ordinary group triple there is just one class in every direction. On $XYZ$ there is just one class for $Z$, while the classes for $X$ are the rows of $B$ up to sign, and those for $Y$ are its columns up to sign. The padded coordinates have entry $+1$ in every base row and column, so two base rows or columns cannot be negatives. The padding and an active index give at least two distinct types. Hence $XYZ$ and $Z$ are intrinsic. The possible exchange of $X,Y$ only transposes the symmetric base matrix.

In each of $X,Y$ the padded class is the unique largest class. Indeed the $N-3n=3n+1$ padded indices outnumber all active indices, and no active row or column of $A$ vanishes. The sign doubling multiplies all class sizes by two. Fix one point of $Z$ and let $S_{xy}$ be its signed incidence matrix on $X,Y$. Choose $a$ and $b$ in the two largest classes, one in each group. The identity
\begin{equation}\label{eq:four}
                  S_{xy} S_{xb} S_{ay} S_{ab}= B_{ij}
\end{equation}
holds for $x=(i,\sigma)$ and $y=(j,\tau)$. Indeed the four signs of the fixed $Z$ point cancel, all row and column signs occur twice and the three base entries using padding are $+1$. No sign labels have to be known in advance.

The matrix on the left of \eqref{eq:four} is $B$ with every row and column duplicated. Halve the multiplicity of every class of identical rows. Equality of columns is preserved because at least one row of every type remains. Then halve every identical-column class as well. This determines $B$ up to independent row and column permutations, even when an original row or column type was repeated. Recover $A$ by mapping sign $+1$ to zero and $-1$ to one. Remove its zero rows and columns.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\i in {0/1,3/2,6/3}{
\node[draw=ink,rounded corners,minimum width=1.65cm,minimum height=.75cm] (r\i) at (\x,2.7) {$R_{\i}$};
\node[draw=ink,rounded corners,minimum width=1.65cm,minimum height=.75cm] (c\i) at (\x,0) {$C_{\i}$};}
\foreach \a/\b in {1/2,2/2,2/1} \draw[sea,very thick] (r\a.south)--(c\b.north);
\draw[ink,thick,dashed] (r1.south)--node[left,font=\small]{$P$}(c1.north);
\draw[rust,thick] (r1.north) .. controls (1.4,4.35) and (8.0,4.35) .. (7.7,1.65) to[out=-98,in=0] (c3.east);
\draw[rust,thick] (r3.south) .. controls (6,1.1) and (4.6,-.9) .. (3,-1) to[out=185,in=-40] (c1.south);
\node[anchor=east,font=\small,text=ink] at (-1,2.7){rows};
\node[anchor=east,font=\small,text=ink] at (-1,0){columns};
\end{tikzpicture}
\caption{The three row and column groups of \eqref{eq:graph}. Straight solid links represent identity blocks. Their three-step paths identify the row and column labels of $P$. Curved links indicate all-ones blocks.}\label{fig:groups}
\end{figure}

In the bipartite graph of this remaining matrix, the first row and column groups have degrees at least $n+1$, the second have degree two, and the third degree $n$. These three degree ranges are disjoint since $n\ge3$. Figure~\ref{fig:groups} depicts the blocks. Starting from a first-group row, the path with degree pattern
\[
                  \text{high},\quad 2,\quad 2,\quad\text{high}
\]
is unique and ends in the first-group column of the same index by the three identity blocks of \eqref{eq:graph}. This determines the pairing of the two high-degree groups intrinsically. Reading the submatrix between them in paired order determines $P$ up to simultaneous permutation. The degree test works for isolated vertices of $G$ as well. This proves part~2.

\subsection{Ranks and catalysis}

For a cut $A$ of the point set let $b(A)$ be the number of separated pairs whose points belong to distinct groups. Each such pair occurs in $m$ blocks. A crossing block contributes exactly two separated pairs and any other block contributes zero. Thus the cut rank is
\[
                         q^{m b(A)/2}.
\]
This depends only on the four groups with the chosen labelling. Each point is in $3m^2/2$ blocks by counting incidences of pairs containing that point. Consequently all local dimensions are $q^{3m^2/2}$, the same even after arbitrary permutations.

The cut $X\cup Y\mid Z\cup W$ meets every block. Its rank $q^{2m^3}$ is a lower bound on border rank by the closed minor conditions. Expanding all the shares gives $q^{2m^3}$ simple tensors over the original field. Applying the same bounds to the $k$th grouped power gives rank exactly $q^{2km^3}$. This proves part~1 of Theorem~\ref{th:design}.

Finally, after any site identification the one-site products are equal. Theorem~\ref{th:main} forces equality of the identified edge systems under either proposed catalytic comparison. The preceding recovery proves the necessity in part~3, and the local isomorphisms induced by graph isomorphisms give sufficiency. This completes the proof.

\begin{corollary}
For each $n\ge3$ there are at least
\[
                       2^{\binom n2}/n!
\]
pairwise incomparable networks on $48n+8$ parties with the ranks of Theorem~\ref{th:design}, even allowing relabelling followed by any of its one-way catalytic comparisons.
\end{corollary}

\begin{proof}
There are $2^{\binom n2}$ simple labelled graphs and every isomorphism class has size at most $n!$. Choose one design for each graph class.
\end{proof}

The size of the rank profile and the amount of information it retains are thus quite different. Even adding exact ordinary and asymptotic ranks to all bipartition spectra does not recover the incidences. The intersections of the one-party variation spaces in \eqref{eq:h} retain precisely the missing triple information for these designs.

\clearpage
\phantomsection

\end{document}